\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{setting}[theorem]{Setting}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\m}{\mathfrak{m}}
\newcommand{\n}{\mathfrak{n}}
\newcommand{\p}{\mathfrak{p}}
\newcommand{\q}{\mathfrak{q}}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\fJ}{\mathfrak{J}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\bb}{\mathbf{b}}
\newcommand{\bc}{\mathbf{c}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\edim}{edim}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\depth}{depth}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\CM}{CM}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\modcat}{mod}
\DeclareMathOperator{\charac}{char}

\begin{document}

\title{Finite Cohen--Macaulay type in arbitrary characteristic}

% Author data: uncomment and fill in before submitting.
% \author{First Author}
% \address{Institution, City, Country}
% \email{name@example.org}

\date{12 December 2026}


\begin{abstract}
A Cohen--Macaulay local ring has \emph{finite Cohen--Macaulay type} if it has only finitely many indecomposable maximal Cohen--Macaulay modules. We study complete local rings with algebraically closed residue field, without any assumption on the characteristic of the ring or of its residue field.

Our main result is a proposed classification of the rings of finite Cohen--Macaulay type of dimension at least three that are not Gorenstein. All of them have dimension exactly three, and they form two families. Rings in the first family are defined by the $2\times 2$ minors of a matrix of parameters. Rings in the second family are the even subrings of regular local rings of dimension three. When the ring and its residue field have the same characteristic, these are the familiar cubic scroll and second Veronese threefold. The proof uses a pencil of rank-one maps, universal extensions and restriction to a canonical divisor.

We also give finite tests, in terms of the ordinary Auslander--Reiten quiver, for normal surfaces and for isolated hypersurface singularities. For a normal surface the test needs only the fundamental module and at most five almost split sequences. The arguments cover mixed characteristic and residue characteristic two. Finally we deduce the classification in dimension at least three over perfect residue fields.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

% ==================================================================
\section{Introduction}
% ==================================================================

\subsection{The question}

Let $(R,\m,k)$ be a commutative noetherian complete local ring of dimension $d$ that is Cohen--Macaulay. Until Section~\ref{sec:perfect} we assume that $k$ is algebraically closed. We write $\CM R$ for the category of finitely generated maximal Cohen--Macaulay (MCM) modules. The ring $R$ has \emph{finite CM type} if $\CM R=\add M$ for some $M\in\CM R$; equivalently, there are only finitely many indecomposable MCM modules up to isomorphism.

A different notion of type will also enter the proof. The \emph{type} of $R$ is the integer
\[
r(R)=\mu_R(\omega_R),
\]
where $\omega_R$ is a canonical module and $\mu_R$ denotes the minimal number of generators. The ring is Gorenstein exactly when $r(R)=1$.

Finite CM type is the commutative counterpart of finite representation type for finite-dimensional algebras, and it is a strong condition. In dimension at least three the Gorenstein case reduces to hypersurfaces, by Herzog's theorem \cite{He}, \cite[Theorem~8.14]{LW}. For rings that are not Gorenstein, two threefolds have long been known to have finite CM type \cite{AR}, \cite{Y}, \cite{L}. Already in the 1980s Herzog and K\"uhl observed that the question of finite CM type for non-Gorenstein rings was not settled, and that no examples other than these two were known \cite[Introduction]{HK}. The two rings also appear in the classification of standard graded rings by Eisenbud and Herzog \cite{EH}, where graded modules are counted up to shift. For complete local rings, however, the classification has remained open, even in characteristic zero.

In this paper we count ordinary (ungraded) MCM modules, including the free module, and we allow the ring and its residue field to have different characteristics.

\subsection{The two families}

When $\charac R=\charac k$ (the \emph{equicharacteristic} case) the two rings are
\[
S_k=k[[x,y,z,u,v]]\Big/I_2\begin{pmatrix}x&y&u\\ y&z&v\end{pmatrix},\qquad
V_k=k[[x^2,xy,xz,y^2,yz,z^2]]\subseteq k[[x,y,z]],
\]
where $I_2$ denotes the ideal of $2\times 2$ minors. Geometrically, $S_k$ is the completed cone over the cubic scroll surface in $\PP^4$, and $V_k$ is the completed cone over the Veronese surface in $\PP^5$.

The following definitions make sense in any characteristic. We consider all rings up to isomorphism.

\begin{enumerate}[label=(\textbf{\Alph*}),leftmargin=2.5em]
\item[(\textbf{S})] Let $Q$ be a complete regular local ring with residue field $k$ and regular parameters $x,y,z,u,v$. Take the quotient of $Q$ by the three $2\times2$ minors of the matrix displayed above.
\item[(\textbf{V})] Let $S=k[[x,y,z]]$, or, if $\charac k=p>0$, let
\[
S=W(k)[[x,y,z]]/(p-F),\qquad F\in(x,y,z)^2,
\]
where every monomial of $F$ has even total degree in $x,y,z$. Give $S$ the $\ZZ/2$-grading in which $x,y,z$ are odd and coefficients are even, and take $R=S_0$, the even part.
\end{enumerate}

Here $W(k)$ is the ring of Witt vectors, the complete unramified discrete valuation ring with residue field $k$ and uniformizer $p$. These presentations need not be unique; for instance, $F=0$ gives the equicharacteristic cover in characteristic $p$.

\subsection{Main results}

\begin{theorem}\label{thm:main}
Let $d\ge 3$ and suppose that $R$ is not Gorenstein. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $R$ has finite CM type.
\item $d=3$ and $R$ belongs to \textup{(S)} or to \textup{(V)}.
\end{enumerate}
The two families have types two and three, respectively. In the equicharacteristic case, for every choice of coefficient field $k\subset R$, the two rings are isomorphic as complete local $k$-algebras to $S_k$ and $V_k$, respectively.
\end{theorem}

In particular, for $d\ge 4$ every ring of finite CM type is Gorenstein.

The equicharacteristic statement about (S) follows by mapping the five variables of $S_k$ to the given parameters over a coefficient field of $R$; the resulting surjection is an isomorphism by dimension and Lemma~\ref{lem:scroll-domain}. For (V), the coefficient field of $R$ and the three odd parameters identify $S$ with $k[[x,y,z]]$ as a graded ring. Parity makes sense even when $2=0$ in $R$.

Our methods also give criteria in every dimension. We call a local ring an \emph{isolated singularity} if it is regular at all nonmaximal primes; this includes regular rings. Below, $e(R)$ denotes the Hilbert--Samuel multiplicity of $\m$.

\begin{theorem}\label{thm:all-dims}
A regular local ring has finite CM type. For a singular ring under our standing hypotheses, finite CM type is equivalent to the following condition, depending on the dimension.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $d=0$: the maximal ideal is principal.
\item If $d=1$: the ring is reduced, and its normalization $\widetilde R$ in the total quotient ring satisfies
\[
\mu_R(\widetilde R)\le 3,\qquad \mu_R\bigl((\m\widetilde R+R)/R\bigr)\le 1 .
\]
\item If $d=2$: the ring is normal, and the procedure of Theorem~\ref{thm:surface} produces a decomposable module $X_i$ for some $1\le i\le 6$. Equivalently, $R$ is normal and has no indecomposable MCM module of rank seven.
\item If $d\ge 3$ and $R$ is not Gorenstein: condition \textup{(2)} of Theorem~\ref{thm:main}. If $d\ge 3$ and $R$ is Gorenstein: $R$ is an isolated hypersurface singularity of multiplicity two that passes the test of Theorem~\ref{thm:hypersurface}. In the equicharacteristic case the latter rings are exactly the hypersurfaces listed in Section~\ref{subsec:tables}.
\end{enumerate}
\end{theorem}

The tests in (3) and (4) start at the free module in the ordinary Auslander--Reiten quiver. They need only finitely many constructions of modules and decompositions into indecomposables, and no list of indecomposables is assumed in advance. For a hypersurface of multiplicity two in dimension $d\ge 3$, it is enough to check the ranks of the modules in the ball of radius $3\cdot 2^{d-1}$ around $R$. These criteria are intrinsic: the tables of equations in Section~\ref{subsec:tables} concern equicharacteristic hypersurfaces only, and the tests make no assumption on how a power series is presented.

\subsection{How the proof works}

Write $L=\omega_R$ and $I=L^*=\Hom_R(L,R)$.

\medskip\noindent\textbf{The basic difficulty.} Over a domain of finite CM type, a family of MCM modules of fixed rank has only finitely many isomorphism classes. To use this, one must tell apart the middle terms of extensions, and distinct extension classes can have isomorphic middle terms. Section~\ref{sec:prelim} provides two tools for this: a lifting criterion for isomorphisms of cokernels (Lemma~\ref{lem:columns}), and a simultaneous rank calculation on tops (Lemma~\ref{lem:rank-test}).

\medskip\noindent\textbf{Necessity in Theorem~\ref{thm:main}.}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Type two} (Section~\ref{sec:scroll}). The two generators of $L$ determine a pencil of maps $I\to R$. A family of modules of rank two gives a lower bound for the degree of the vector of maximal minors of the pencil, after the common factor is cancelled, and Koszul homology gives an upper bound. The case of equality is the scroll.
\item \emph{Type at least three} (Sections~\ref{sec:universal}--\ref{sec:surface}). Universal extensions and a factorization of $L$ give
\[
\Ext^1_R(L,R)=0\qquad\text{and}\qquad\edim(R/LI)\le 1 .
\]
For a general $b\in I$ we then study $N=I/bR$ on the canonical divisor $B=R/bL$. This forces $d=3$ and identifies $B$ with a quadratic surface. A second application of the pencil argument gives $L^{[2]}\simeq R$, and the canonical double cover is then regular with three odd parameters.
\end{enumerate}

\medskip\noindent\textbf{Sufficiency, and the other criteria.} Section~\ref{sec:AR} shows that a bound on ranks in one component of the Auslander--Reiten quiver already gives finiteness of the whole category. Section~\ref{sec:two-threefolds} determines the indecomposable modules for both families. The same component argument also gives the surface criterion (Section~\ref{sec:surface-test}) and the hypersurface criterion (Section~\ref{sec:hypersurface-test}). They share a graph construction: the surface test uses rank as an additive function, while the hypersurface test uses a defect supported near the free module. Section~\ref{sec:covers} treats cyclic covers and multiplicity, and Section~\ref{sec:all-dims} completes the proof of Theorem~\ref{thm:all-dims}. Finally, Section~\ref{sec:perfect} treats perfect residue fields and derives consequences for the trace of the canonical module, for multiplicity and for rationality.

\subsection{How to read this paper}

Sections~\ref{sec:prelim}--\ref{sec:surface} prove the necessity part of Theorem~\ref{thm:main}, Sections~\ref{sec:AR}--\ref{sec:two-threefolds} the sufficiency part, and Sections~\ref{sec:surface-test}--\ref{sec:all-dims} the criteria of Theorem~\ref{thm:all-dims}. The last group can be read independently of Sections~\ref{sec:scroll}--\ref{sec:surface}. Notation is collected in Table~\ref{tab:notation}. Each section begins with a short paragraph saying what it proves and why.

% ==================================================================
\section{Preliminaries}\label{sec:prelim}
% ==================================================================

This section fixes notation and conventions, collects the facts about depth and canonical duality that we use throughout, and proves the two finiteness tools: a criterion for telling cokernels apart (Lemma~\ref{lem:columns}) and a simultaneous rank test (Lemma~\ref{lem:rank-test}).

\subsection{Notation and conventions}

Numbered references to the book of Leuschke and Wiegand \cite{LW} use its public manuscript of 9~March~2011; the numbering of the printed edition is different. Over a local ring $A$, a \emph{CM module} means a maximal Cohen--Macaulay module unless a smaller dimension is specified, and we include the zero module in $\CM A$. Modules are finitely generated unless stated otherwise. For a ring $A$ we write $\modcat A$ for the category of finitely generated modules, and $\add X$ for the full subcategory of direct summands of finite direct sums of copies of~$X$.

Following \cite[Conventions]{IW}, we write $fg$ for the composite ``first $g$, then $f$''. Matrices act on columns, and spaces of column vectors carry the natural left action of their matrix algebra. We write $X^{\oplus a}$ for direct sums and also allow $A^a$ for a free module. For a finite-dimensional $k$-vector space $V$ we write $V^\star=\Hom_k(V,k)$ for the dual space.

For a local ring $(A,\q,k)$ we put $\ol X=X/\q X$, $\mu_A(X)=\dim_k\ol X$ and $\edim A=\mu_A(\q)$. We call $\ol X$ the \emph{top} of $X$, and an element $x\in X$ \emph{primitive} if $\ol x\neq 0$. A surjection from a finite free module is a \emph{minimal free cover} if it induces an isomorphism on tops, and we write $\Omega_AX$ for its kernel. A property holds for \emph{general} elements of a finite-dimensional vector space if it holds on a nonempty Zariski open subset; a finite intersection of such open sets is nonempty because $k$ is infinite.

Whenever an element $c\in k$ is used as a coefficient of a vector over $R$, we choose a lift $\tilde c\in R$. In computations on tops the choice of lift does not matter. In particular, linear combinations on tops make sense even when $R$ contains no coefficient field, as happens in mixed characteristic.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$\CM A$ & maximal Cohen--Macaulay $A$-modules, including $0$\\
$U$ & the punctured spectrum $\Spec R\setminus\{\m\}$\\
$L=\omega_R$, $I=L^*$ & the canonical module and its dual $\Hom_R(L,R)$\\
$T=LI$ & the trace ideal $\tr_RL$ of the canonical module\\
$r(R)=\mu_R(L)$ & the type of $R$\\
$X^*$, $X^\dagger$ & $\Hom_A(X,A)$ and $\Hom_A(X,\omega_A)$\\
$V^\star$ & the $k$-linear dual of a vector space $V$\\
$\ol X$ & the top $X/\q X$; $x$ is \emph{primitive} if $\ol x\neq 0$\\
$M^{[i]}$ & the reflexive power $(M^i)^{**}$ of a rank-one module\\
$\Omega_AX$ & the kernel of a minimal free cover of $X$\\
$\add X$ & summands of finite direct sums of copies of $X$\\
$a(Y,X)$ & number of arrows $Y\to X$ in the Auslander--Reiten quiver (Section~\ref{sec:AR})\\
\bottomrule
\end{tabular}
\caption{Notation used throughout the paper.}
\label{tab:notation}
\end{table}

\begin{setting}\label{setting}
Until Section~\ref{sec:AR} we assume that $d\ge 3$ and that $R$ is not Gorenstein and has finite CM type. We write $U=\Spec R\setminus\{\m\}$. An assertion \emph{on $U$} means that it holds after localizing at every prime $\p\neq\m$.
\end{setting}

By Auslander's theorem \cite{Au}, \cite[Theorem~6.12]{LW}, $R$ is regular on $U$, and Serre's criterion then shows that $R$ is a normal domain. Every $X\in\CM R$ is locally free on $U$: for $\p\in U$, the module $X_\p$ is MCM over the regular local ring $R_\p$, hence free by the Auslander--Buchsbaum formula. The bidual map of $X$ is therefore an isomorphism on $U$, and hence everywhere by Lemma~\ref{lem:depth}(1)--(2). By the Krull--Schmidt theorem \cite[Theorem~1.7 and Corollaries~1.8--1.9]{LW}, every module is a finite direct sum of indecomposables with local endomorphism rings. Since every nonzero summand has positive rank, there are only finitely many objects of $\CM R$ of each fixed rank, up to isomorphism. This is the form in which we use finite CM type.

\subsection{Depth and duality}

We collect the elementary facts used throughout. Let $(A,\q,k)$ be a complete Cohen--Macaulay local ring of dimension $e\ge 2$, possibly with zero divisors, and write
\[
X^*=\Hom_A(X,A),\qquad X^\dagger=\Hom_A(X,\omega_A).
\]
Canonical duality $(-)^\dagger$ is an exact duality on $\CM A$. For $0\neq X\in\modcat A$ we have
\[
e-\depth_AX=\max\{\,i : \Ext^i_A(X,\omega_A)\neq 0\,\}.
\]
For a CM module of dimension $e-j$ only the group in degree $j$ can be nonzero, and $\Ext^j_A(-,\omega_A)$ is a duality on such modules \cite[Theorems~9.3 and 9.7]{LW}. Consequently, for a map $f\colon X\to Y$ in $\CM A$,
\begin{equation}\label{eq:cm-cokernel}
f\text{ is injective with CM cokernel}\iff f^\dagger\colon Y^\dagger\to X^\dagger\text{ is surjective.}
\end{equation}
For the implication from right to left, apply the duality to the kernel sequence of $f^\dagger$; its kernel is CM by the depth lemma. Here and below, a ``CM cokernel'' over $A$ means a cokernel that lies in $\CM A$.

\begin{lemma}\label{lem:depth}
Let $A$ be as above.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $\depth Y\ge 2$, then $\depth\Hom_A(X,Y)\ge 2$ for every $X\in\modcat A$.
\item A homomorphism between modules of depth at least two that is an isomorphism away from $\q$ is an isomorphism.
\item Suppose that $M$ has depth at least two and is locally free of rank one away from $\q$. Then $M\simeq M^{**}$ and $\End_A(M)=A$ via the natural maps. If $e\ge 3$, then $\Ext^1_A(M,M)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A finite free presentation of $X$ expresses $\Hom_A(X,Y)$ as the kernel of a map between direct sums of copies of $Y$. The image of that map has depth at least one. Now apply the depth lemma, with the convention that the zero module has depth $\infty$.

(2) The kernel has finite length and lies in a module of positive depth, so it is zero. The cokernel has finite length, and by the depth lemma it has depth at least one, so it is zero as well.

(3) The two natural maps are isomorphisms away from $\q$, so (1) and (2) apply. For the last claim, take a presentation $0\to Z\to A^s\to M\to 0$. Applying $\Hom_A(-,M)$ gives an exact sequence
\[
0\longrightarrow A\longrightarrow M^{\oplus s}\longrightarrow\Hom_A(Z,M)\longrightarrow\Ext^1_A(M,M)\longrightarrow 0 .
\]
When $e\ge 3$, the image of the middle map has depth at least two. Its inclusion into $\Hom_A(Z,M)$ is an isomorphism away from $\q$, hence an isomorphism by (1) and (2).
\end{proof}

\medskip\noindent\textbf{Rank-one modules as fractional ideals.}
We identify reflexive $R$-modules of rank one with fractional ideals in the fraction field, and maps between them with multiplication by elements of that field. Products and powers of ideals are ordinary products, unless we write $M^{[i]}=(M^i)^{**}$ for the reflexive power. Such modules are locally free of rank one on $U$, because regular local rings are factorial. We use the following rule repeatedly: an inclusion of reflexive fractional ideals that is an equality on $U$ is an equality, by Lemma~\ref{lem:depth}. More generally, a scalar that carries $X$ into a reflexive ideal $Y$ on $U$ carries $X$ into $Y$ over $R$, since $Y$ is the intersection of its localizations at height-one primes inside the fraction field \cite[Tag~0EBJ]{SP}. Throughout we write
\[
L=\omega_R,\qquad I=L^*,\qquad T=LI=\tr_RL .
\]
The trace $T$ is the sum of the images of all maps $L\to R$. It is a proper $\m$-primary ideal, because $L$ is not free but is free on $U$.

\subsection{Telling cokernels apart}

The following lemma gives conditions under which every isomorphism between cokernels comes from a change of bases in a fixed presentation. It is our main way of turning finite CM type into a finiteness statement in linear algebra.

\begin{lemma}\label{lem:columns}
Let $H\in\CM R$ with $\Ext^1_R(H,R)=0$, and consider maps $f\colon R^q\to H$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f^\dagger$ is surjective, and
\item $hf$ has entries in $\m$ for every $h\colon H\to R$.
\end{enumerate}
If $\coker f\simeq\coker f'$ for two such maps, then $gf=f'u$ for some $g\in\Aut_R(H)$ and $u\in\GL_q(R)$. Consequently, for fixed $H$ and $q$, the column spaces of the maps $\ol f$ fall into only finitely many orbits under the action of $\Aut_R(H)$ on $\ol H$.
\end{lemma}

\begin{proof}
By~\eqref{eq:cm-cokernel}, these maps are injections with CM cokernels of a fixed rank. Lift an isomorphism of cokernels and its inverse to maps $g,g'\colon H\to H$, using $\Ext^1_R(H,R^q)=0$. Then $g'g-1=fh$ for some $h\colon H\to R^q$. By (b), the square of $fh$ vanishes modulo $\m$. Thus $g'g$ is invertible on the top, and so is $g$. By Nakayama's lemma $g$ is surjective, and hence invertible because $H$ is noetherian. It identifies the kernels, which gives the matrix $u$. The finiteness assertion follows from Setting~\ref{setting}.
\end{proof}

If $H$ has no free summand, condition~(b) holds automatically. To check condition~(a), it suffices by Nakayama's lemma to check that, for the columns $v_1,\dots,v_q$ of $\ol f$, the evaluation map
\begin{equation}\label{eq:evaluation}
\Hom_R(H,L)\longrightarrow\ol L^{\oplus q},\qquad h\longmapsto\bigl(\ol h(v_1),\dots,\ol h(v_q)\bigr)
\end{equation}
is onto. If $MM^\dagger=L$ for a module $M$ of rank one, it is enough to obtain surjectivity with $M$ in place of $L$: we can then compose with all multipliers $M\to L$ and take sums, separately in each coordinate.

\subsection{A simultaneous rank test}

Let $M$ be a nonfree reflexive $R$-module of rank one such that $D=M^*$ lies in $\CM R$, and put $W=\ol M$. For $s\in M$ with $\ol s\neq 0$ put
\[
B_s=R/sD,\qquad N_s=M/Rs .
\]
Since $M$ is not free, $MD\subseteq\m$. So $sD$ is a nonzero proper ideal in a domain, and $\dim B_s\le d-1$. The depth lemma applied to $0\to D\xrightarrow{s}R\to B_s\to 0$ gives $\depth B_s\ge d-1$. Hence $B_s$ is Cohen--Macaulay of dimension $d-1$. Moreover $N_s$ is a $B_s$-module, since $DM\subseteq R$.

\begin{lemma}\label{lem:rank-test}
For every lift $s$ of a general vector $\ol s\in W$, put $B=B_s$, $\n=\m B$ and $N=N_s$. Then for every $Z\in\CM B$, every $\lambda\colon Z\to\n$ and every $u\in N$,
\begin{equation}\label{eq:rank-test}
\lambda u\in\n\Hom_B(Z,N),\qquad\text{where }(\lambda u)(z)=\lambda(z)u .
\end{equation}
In particular, if $\mu_R(M)=2$, then $B$ is regular.
\end{lemma}

In words: on a general divisor of a section of $M$, a map from an MCM module into the maximal ideal, multiplied by an element of $N$, is always ``small''. We use this twice. Here it shows that $B$ is regular when $M$ has two generators. In Section~\ref{sec:restriction} it is the key input on the canonical divisor.

\begin{proof}
\emph{Step 1: choosing $s$.} For each $X\in\CM R$ consider the matrix
\[
F_s\colon\ol{\Hom_R(X,D)}\longrightarrow\ol{\Hom_R(X,R)},\qquad \ol f\longmapsto\ol{sf}.
\]
Its entries depend $k$-linearly on $\ol s$, since $\m M$ induces the zero map. For each indecomposable $X$, the locus where the rank of $F_s$ is maximal is open and nonempty. There are only finitely many such $X$, and ranks add on direct sums. We can therefore fix $s$ at which all these ranks are maximal, before choosing $Z$. For every $t\in M$ we then have
\begin{equation}\label{eq:kernel-image}
F_t(\ker F_s)\subseteq\im F_s .
\end{equation}
Indeed, put $F_s$ in block form, with an identity block of size $\rho=\rank F_s$ and zeros elsewhere. In any minor of size $\rho+1$ of $F_s+xF_t$ that contains this block, the coefficient of $x$ is the corresponding entry of the lower right block of $F_t$. By maximality of the rank, it is zero.

\emph{Step 2: lifting to $R$.} Take a surjection $P\to Z$ with $P$ finite free over $R$. Its kernel $X$ lies in $\CM R$ by the depth lemma. Lift the composite $P\to Z\xrightarrow{\lambda}\n$ to a row $v\colon P\to R$ with entries in $\m$. Since $v(X)\subseteq sD$, there is a map $f=(v|_X)/s\colon X\to D$. Then $sf\in\m\Hom_R(X,R)$, since $v$ is a linear combination of coordinate projections with coefficients in $\m$. By~\eqref{eq:kernel-image} there is a map $g\colon X\to D$ with
\[
tf-sg\in\m\Hom_R(X,R).
\]

\emph{Step 3: back to $B$.} To read this relation over $B$, use the $R$-linear map
\[
\Phi\colon\Hom_R(X,R)\longrightarrow\Hom_B(Z,N),\qquad
\Phi(h)(z)=\bigl[\,a\longmapsto h((sa)p)\,\bigr]\ \in D^*/Rs=M/Rs,
\]
where $p\in P$ lifts $z$ and $a\in D$. This makes sense because $(sD)P\subseteq X$. Changing $p$ by an element $x\in X$ changes the multiplier by $s\,h(x)\in Rs$. Also $\Phi(sg)=0$, because $a\mapsto g((sa)p)$ is an element of $\End_R(D)=R$. Finally, $\Phi(tf)(z)$ is the class of $t\,v(p)$, that is, $\Phi(tf)=\lambda\,(t+Rs)$. Since $\Phi$ maps $\m\Hom_R(X,R)$ into $\n\Hom_B(Z,N)$, this proves~\eqref{eq:rank-test} for every $u=t+Rs$.

\emph{Step 4: two generators.} Suppose $\mu_R(M)=2$. For lifts $s,t$ of a basis of $W$ we have
\begin{equation}\label{eq:two-gen}
0\longrightarrow D\xrightarrow{\ (-t,\,s)^t\ }R^2\xrightarrow{\ (s,\,t)\ }M\longrightarrow 0 .
\end{equation}
Indeed, over the fraction field a relation is a multiple of $(-t,s)^t$, and the multiplier lies in $D$ exactly when both entries lie in $R$. Thus $N\simeq B$ via $t+Rs\mapsto 1$. If $B$ were singular, then $\Omega^{d-1}_Bk$ would be CM and nonfree, by the regularity criterion of Auslander, Buchsbaum and Serre. Take a nonfree indecomposable summand $Z$. It embeds in a free module, so $\Hom_B(Z,B)\neq 0$, but every map $Z\to B$ has image in $\n$. Applying~\eqref{eq:rank-test} with $u=1$ contradicts Nakayama's lemma.
\end{proof}

% ==================================================================
\section{Two-generated modules and the cubic scroll}\label{sec:scroll}
% ==================================================================

In this section we recognize the scroll. Throughout we assume $\mu_R(M)=2$ in Lemma~\ref{lem:rank-test}. We shall use the argument three times: for a factor of $L$ (Section~\ref{sec:factor}), for $I$ (Corollary~\ref{cor:mu-I}), and finally for $I^{[2]}$ (Section~\ref{sec:surface}). In particular, $M$ itself need not be CM. The main result is Proposition~\ref{prop:scroll}. When $M=L$, the argument attaches to $L$ a number $\delta$, the degree of a pencil of matrices, and proves
\[
2(d-1)-1\le\delta\le 3 .
\]
This forces $d=3$, and the case of equality determines the scroll.

\medskip\noindent\textbf{Setup.}
Fix minimal generators $a,b$ of $M$ such that $B_a$ is regular; they exist by Lemma~\ref{lem:rank-test}. Put
\[
V=\m/\m^2,\qquad v=\dim_kV,\qquad c=v-d,\qquad u=c+1,\qquad J=D^\dagger .
\]
For $\lambda,\nu\in k$ write $s=\tilde\lambda a+\tilde\nu b$, and consider the matrix pencil
\[
A_s\colon\ol D\longrightarrow V,\qquad\ol g\longmapsto sg\bmod\m^2 .
\]
Since $MD\subseteq\m$, this depends only on $\ol s=\lambda\ol a+\nu\ol b$, and $A_s=\lambda A_a+\nu A_b$. As a pencil parameter, $s\neq 0$ means $(\lambda,\nu)\neq(0,0)$. A nonzero member is \emph{regular} if $B_s$ is regular, and \emph{singular} otherwise. The rank of $A_s$ equals $v-\edim B_s$; in particular, for $s\neq 0$, the ring $B_s$ is regular exactly when this rank is $u$.

By Lemma~\ref{lem:rank-test} regular members exist. We have $\mu_R(D)=u$. Indeed, choose $u$ elements of $aD$ with linearly independent linear parts, and complete them to a minimal system of generators of $\m$. The quotient of $R$ by the chosen $u$ elements has embedding dimension $d-1$ and surjects onto $B_a$, which has dimension $d-1$. It is therefore a regular local domain of dimension $d-1$, and the surjection is an isomorphism. Hence the chosen elements generate $aD$, and the assertion follows.

\subsection{The degree of the pencil}

The following map records $p$ consecutive copies of the relation $(-b,a)$ in~\eqref{eq:two-gen}, reduced modulo $\m^2$. For $p\ge 1$ let
\[
\Delta_p\colon\ol D^{\oplus(p+1)}\longrightarrow V^{\oplus p},\qquad(h_0,\dots,h_p)\longmapsto\bigl(A_ah_i-A_bh_{i-1}\bigr)_{i=1}^{p}.
\]
Take the vector of maximal minors of $A_s$, as polynomials in $\lambda,\nu$, and divide out their greatest common divisor in $k[\lambda,\nu]$. We write $\delta$ for the common degree of the nonzero coordinates of the result. At each regular member, these coordinates are the Pl\"ucker coordinates of $\im A_s$, so $\delta$ measures how much $\im A_s$ moves in the Grassmannian. For $M=L$ we shall obtain $2(d-1)-1\le\delta\le 3$.

\begin{lemma}\label{lem:degree}
Let $\delta$ be the degree just defined.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\dim_k\coker\Delta_p\ge p(d-1)-\delta$.
\item Suppose there is a nonzero homogeneous polynomial vector $Q(\lambda,\nu)$ of degree $l$ in $\bigwedge^uV$ that spans $\bigwedge^u\im A_s$ for general $s$, and vanishes whenever $s\neq 0$ and $\rank A_s<u$. Then $\delta\le l$. If equality holds, then $A_s$ is injective for every $s\neq 0$, and $u=\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Identify $V=\ol D\oplus V'$ using the injection $A_a$, and write $A_ax=(x,0)$ and $A_bx=(Cx,Ex)$. Let $H$ be the largest $C$-stable subspace of $\ker E$, that is,
\[
H=\bigcap_{i\ge 0}\ker(EC^i).
\]
We claim that $\delta=u-\dim_kH$. Use bases beginning with a basis of $H$, in both source and target. On $H$ the pencil acts by $\lambda\cdot 1+\nu C|_H$. The induced pencil $\ol D/H\to V/H$ is injective for every $s\neq 0$: a nonzero kernel vector $x+H$ would give $\nu\neq 0$, $Ex=0$ and $Cx\in kx+H$, contrary to the maximality of $H$. Taking the exterior product of the columns, we can therefore factor out $\det(\lambda\cdot 1+\nu C|_H)$. The remaining vector is the wedge of the fixed basis of $H$ and of lifts of the quotient columns. It has degree $u-\dim_kH$ and never vanishes on $\PP^1(k)$. Since $k$ is algebraically closed, its coordinates have no common nonconstant factor. This proves the claim.

(1) For every $x\in H$ we have $(x,Cx,\dots,C^px)\in\ker\Delta_p$. Hence
\[
\dim_k\coker\Delta_p\ \ge\ pv-(p+1)u+\dim_kH\ =\ p(d-1)-\delta .
\]

(2) The vector $Q$ is a rational multiple of the remaining vector above. In lowest terms the denominator divides every coordinate of that vector, so the multiple is a polynomial. If the degrees are equal, it is a nonzero constant. Then $Q$ never vanishes on $\PP^1(k)$, so the rank never drops. The original maximal minors then have no common factor, which gives $u=\delta$.
\end{proof}

\subsection{The upper bound from the Koszul complex}

Multiplication by $s\colon D\to R$ induces, by canonical duality, a map $L\to J$, which is again multiplication by $s$. On tops we write this map as
\[
\sigma_s\colon\ol L\longrightarrow\ol J .
\]

\begin{lemma}\label{lem:koszul}
For every regular member $s$ we have $\dim_k\coker\sigma_s=1$.

Suppose that $h(\lambda,\nu)\in(\ol J)^\star$ is a nonzero homogeneous polynomial vector of degree $l$ with $h(\lambda,\nu)\sigma_s=0$. Then $\delta\le l+1$. More precisely, there is a vector $Q$ as in Lemma~\ref{lem:degree}\textup{(2)} of degree $l+1$, nonzero at every regular member where $h$ is nonzero. If $\delta=l+1$, then $u=\delta$ and $B_s$ is regular for every $s\neq 0$.
\end{lemma}

\begin{proof}
\emph{Koszul homology of CM modules.} Let $K(X)$ denote the Koszul complex on a minimal system of generators of $\m$ with coefficients in $X$, and $H_i(X)$ its homology. For $X\in\CM R$ there are natural isomorphisms
\begin{equation}\label{eq:koszul-top}
H_i(X)=0\quad(i>c),\qquad H_c(X)\simeq\bigl(\ol{X^\dagger}\bigr)^\star .
\end{equation}
To see this, choose the first $d$ generators to form a system of parameters $\mathbf x$, as follows. At each step, work in the quotient by the preceding generators. The associated primes give finitely many proper subspaces of the new cotangent space; they are proper by Nakayama's lemma, since the quotient has positive depth. Choose a linear part outside their union and lift it. This gives a regular sequence whose linear parts are independent, and it is also regular on every nonzero $X\in\CM R$. Taking homology first in these $d$ elements leaves the Koszul complex of the remaining $c$ generators on $X_0=X/\mathbf xX$, whose last homology is $\soc X_0$. For $R_0=R/(\mathbf x)$, canonical duality modulo this regular sequence gives
\[
X^\dagger/\mathbf xX^\dagger\simeq\Hom_{R_0}(X_0,\omega_{R_0}).
\]
This follows by reducing one element at a time, using $\Ext^1_R(X,L)=0$ and its analogues over the quotients. Since $\omega_{R_0}$ is the injective hull of $k$ over the Artinian ring $R_0$, the right side is the Matlis dual of $X_0$. Fix $\soc\omega_{R_0}\simeq k$, and write $D_0$ for this Matlis duality. Then $D_0\bigl(D_0(X_0)/\m D_0(X_0)\bigr)=\soc X_0$ by biduality, and on modules killed by $\m$, $D_0$ is ordinary $k$-duality. This proves~\eqref{eq:koszul-top}, naturally in $X$.

\emph{The image of $H_u(B_s)$.} For each $s\neq 0$, the homology sequence of $0\to D\xrightarrow{s}R\to B_s\to 0$ gives an exact sequence
\begin{equation}\label{eq:koszul-seq}
0\longrightarrow H_u(B_s)\xrightarrow{\ \partial_s\ }H_c(D)\xrightarrow{\ \sigma_s^\star\ }H_c(R).
\end{equation}
We fix the Koszul complex and the identifications~\eqref{eq:koszul-top} once for all $s$. The map $B_s\to k$ induces
\[
H_u(B_s)\longrightarrow H_u(k)={\textstyle\bigwedge^u}V ,
\]
and we claim that its image is $\bigwedge^u\im A_s$. To see this, change the minimal generators of $\m$ so that the first $\rank A_s$ of them lie in $sD$ and the others give minimal generators of the maximal ideal of $B_s$. This change induces the corresponding exterior change of basis on $H_u(k)$. Over $B_s$ the first generators are zero, so the Koszul complex is a direct sum of shifted copies of the complex on the remaining generators. In the latter complex, every cycle of positive degree has coefficients in the maximal ideal. Indeed, for a coefficient indexed by a nonempty set $F$, choose $i\in F$. In the boundary equation indexed by $F\setminus\{i\}$, that coefficient multiplies the $i$-th generator. Reducing modulo the square of the maximal ideal and using linear independence forces its constant term to vanish. Thus only wedges of the first $\rank A_s$ basis vectors survive, and all these wedges are cycles. This proves the claim. When $B_s$ is regular, the remaining generators form a regular sequence, so $H_u(B_s)$ is one-dimensional and maps injectively. By~\eqref{eq:koszul-seq} this proves the first assertion.

\emph{The degree bound.} Choose cycles in $K_c(D)$ representing the coefficients of $h$ under~\eqref{eq:koszul-top}; this gives a polynomial cycle $z$ of degree $l$. By hypothesis, every coefficient of $(\lambda a+\nu b)z$, with $\lambda,\nu$ formal variables over $R$, is a boundary in $K_c(R)$: its homology class is a coefficient of $\sigma_s^\star h=0$ in $H_c(R)\otimes_kk[\lambda,\nu]$. This calculation does not need a coefficient field, because $\m$ kills Koszul homology and we lift only the individual coefficients of $h$ to cycles. Choosing preimages of the boundaries coefficient by coefficient, we obtain a homogeneous $y$ of degree $l+1$ in $K_u(R)$ with
\[
d_Ky=(\lambda a+\nu b)z .
\]
At each $s\neq 0$, first evaluate at the chosen lifts $\tilde\lambda,\tilde\nu$. The reduction of $y$ to $K_u(B_s)$ is a cycle whose class maps to $h(\lambda,\nu)$ under $\partial_s$. Hence $Q=y\bmod\m$ spans $\bigwedge^u\im A_s$ at every regular member with $h(\lambda,\nu)\neq 0$, and vanishes wherever the rank drops. Now apply Lemma~\ref{lem:degree}(2).
\end{proof}

\begin{corollary}\label{cor:constant}
Suppose that a nonzero functional on $\ol J$ kills $\sigma_s(\ol L)$ for all $s$. Then the pencil has a unique singular point in $\PP^1(k)$. All regular members have the same image $V_0$ in $V$, of codimension $d-1$, and the image at the singular point also lies in $V_0$.
\end{corollary}

\begin{proof}
A constant $h$ in Lemma~\ref{lem:koszul} gives a vector $Q$ that is linear in $(\lambda,\nu)$, so $\delta\le 1$. Equality would give $u=1$, whereas $u=\mu_R(D)\ge 2$ because $M$ is reflexive and not free. Thus $\delta=0$, and by the proof of Lemma~\ref{lem:degree} the vector $Q$ is a fixed nonzero wedge times a linear form. The unique zero of this form is exactly the singular point. A nonzero decomposable wedge determines its subspace, namely the set of vectors whose wedge with it vanishes. This proves that the image is constant on the regular locus, and the last assertion follows by linearity.
\end{proof}

\subsection{The lower bound from rank-two modules}

We now assume $M\in\CM R$; by~\eqref{eq:two-gen} this implies $D\in\CM R$. We distinguish the ordinary ideal power $M^p$ from the direct sum $M^{\oplus p}$. The idea of the next lemma is to build an MCM module of rank two for every line in $\coker\Delta_p$, and to show that different lines give non-isomorphic modules.

\begin{lemma}\label{lem:lower}
If $p\ge 1$ and $M^p\in\CM R$, then
\[
\dim_k\coker\Delta_p\le 1\qquad\text{and}\qquad p(d-1)-1\le\delta .
\]
\end{lemma}

\begin{proof}
\emph{A presentation of $M^p$.} The generators $a^{p-i}b^i$, $0\le i\le p$, give a presentation
\begin{equation}\label{eq:power-presentation}
0\longrightarrow D^{\oplus p}\xrightarrow{\ A\ }R^{p+1}\xrightarrow{\ \epsilon\ }M^p\longrightarrow 0,\qquad
A=\begin{pmatrix}
-b & & 0\\
a & \ddots & \\
 & \ddots & -b\\
0 & & a
\end{pmatrix}.
\end{equation}
Here column $i$ has entries $-b$ and $a$ in rows $i-1$ and $i$, with rows numbered from zero. The presentation is exact on $U$, since locally $a$ or $b$ generates $M$. The map $A$ is injective, by its generic rank, and its image and $\ker\epsilon$ both have depth at least two, so Lemma~\ref{lem:depth} shows that they agree.

\emph{A family of rank-two modules.} For a row $\zeta\in\m^{\oplus p}$ form
\[
E_\zeta=\coker\Bigl(D^{\oplus p}\xrightarrow{\ \left(\begin{smallmatrix}\zeta\\ A\end{smallmatrix}\right)\ }D\oplus R^{p+1}\Bigr).
\]
The first summand $D$ embeds into $E_\zeta$, because $A$ is injective, and the quotient is $\coker A=M^p$. Thus $E_\zeta$ is CM of rank two.

\emph{Isomorphisms between them.} Suppose $E_\zeta\simeq E_\eta$. We can lift this isomorphism to a commutative diagram
\[
\begin{array}{ccccccccc}
0&\longrightarrow&D^{\oplus p}&\xrightarrow{\left(\begin{smallmatrix}\zeta\\ A\end{smallmatrix}\right)}&D\oplus R^{p+1}&\longrightarrow&E_\zeta&\longrightarrow&0\\
&&\Big\downarrow{\scriptstyle\tau}&&\Big\downarrow{\scriptstyle G}&&\Big\downarrow{\scriptstyle\wr}&&\\
0&\longrightarrow&D^{\oplus p}&\xrightarrow{\left(\begin{smallmatrix}\eta\\ A\end{smallmatrix}\right)}&D\oplus R^{p+1}&\longrightarrow&E_\eta&\longrightarrow&0 .
\end{array}
\]
Indeed, $\Ext^1_R(D,D)=0$ by Lemma~\ref{lem:depth}(3), hence $\Ext^1_R(D\oplus R^{p+1},D^{\oplus p})=0$. Applying $\Hom_R(D\oplus R^{p+1},-)$ to the lower row gives the lift $G$, which then induces $\tau$ on the kernels. Write
\[
G=\begin{pmatrix}u_0 & h\\ g & F\end{pmatrix}.
\]
Here $u_0\in R$, $h$ has entries in $D$, $g$ has entries in $M$, and $F$ and $\tau$ have entries in $R$. Both presentation maps vanish on tops, since the entries of $\zeta$ and $\eta$ lie in $\m$ and $MD\subseteq\m$. Thus $\ol G$ is identified with the given isomorphism on tops. It is block upper triangular, since $g(D)\subseteq\m R^{p+1}$. In particular $u_0$ is a unit and $\ol F$ is invertible. The diagram gives
\begin{equation}\label{eq:lift-equations}
u_0\zeta+hA=\eta\tau,\qquad g\zeta+FA=A\tau .
\end{equation}

\emph{The Kronecker module.} Reduce the second equation modulo $\m M$. The term $g\zeta$ vanishes, so the independence of $\ol a$ and $\ol b$ gives $\ol F U_i=U_i\ol\tau$, where $U_0,U_1\colon k^p\to k^{p+1}$ are the inclusions onto the first and the last $p$ coordinates. In other words, $(\ol\tau,\ol F)$ is an endomorphism of the Kronecker module with arrows $U_0,U_1$. To see that it is scalar, identify $k^p$ and $k^{p+1}$ with the polynomials of degree less than $p$ and at most $p$, respectively. Then $U_0(f)=f$ and $U_1(f)=xf$, and the two identities read
\[
\ol F(f)=\ol\tau(f),\qquad\ol F(xf)=x\,\ol\tau(f)\qquad(\deg f<p).
\]
Thus $\ol F(x^j)=x^j\,\ol\tau(1)$ for $0\le j\le p$. Since $\ol F$ is invertible and $\deg\ol F(x^p)\le p$, the polynomial $\ol\tau(1)$ is a nonzero constant. This argument also works for $p=1$.

\emph{Conclusion.} Modulo $\m^2$, the term $hA$ is exactly $\Delta_p(\ol h)$. So the first equation of~\eqref{eq:lift-equations} shows that the classes of $\zeta$ and $\eta$ in $\coker\Delta_p$ are proportional. Every vector of this cokernel has a lift $\zeta$. Distinct lines in $\coker\Delta_p$ would therefore give non-isomorphic CM modules of rank two, and there are only finitely many of these. This proves the first inequality, and Lemma~\ref{lem:degree}(1) gives the second.
\end{proof}

\subsection{Recognizing the scroll}

We first record a fact about the equations of the scroll over an arbitrary regular local base.

\begin{lemma}\label{lem:scroll-domain}
For a regular system of parameters $x,y,z,u,v$ of a complete regular local ring $Q$, the quotient of $Q$ by the minors defining \textup{(S)} is a three-dimensional Cohen--Macaulay domain of type two.
\end{lemma}

\begin{proof}
\emph{The polynomial case.} Over the polynomial ring $k[x,y,z,u,v]$ the same minors define the standard scroll. To see directly that this is a domain, map the five variables to $as^2$, $ast$, $at^2$, $bs$, $bt$ in $k[a,b,s,t]$. In a product of $i$ variables from the first three and $j$ variables from the last two, use $xv=yu$ and $yv=zu$ to move as much of the $t$-degree as possible into the first group, and there use $y^2=xz$ to reduce the exponent of $y$ to at most one. The result is uniquely determined by $i$, $j$ and the total $t$-degree, and distinct resulting monomials have distinct images. The image has dimension three, since $x,y,u$ are algebraically independent and $z,v$ are rational functions of them.

\emph{Passing to $Q$.} The graded Hilbert--Burch complex of these three minors is exact in positive degrees, since their ideal has height two. The same complex over $Q$, filtered by powers of the maximal ideal with shifts $0,2,3$, has this graded complex as its associated graded complex. Exactness lifts, and the associated graded ring of the quotient is the polynomial scroll. Indeed, a leading relation is a combination of the two graded syzygies; subtracting lifts raises its order, and the iteration converges by completeness. This proves exactness, and the same cancellation applied to a combination of minors shows that its initial form lies in the graded ideal. Thus the quotient is a domain of dimension three. Its minimal resolution has length two and last rank two, which gives both the depth and the type.
\end{proof}

We allow a product of several ideals in the next proposition, because this situation arises in Section~\ref{sec:factor}.

\begin{proposition}\label{prop:scroll}
Suppose that $L=A_1\cdots A_q$ is an ordinary product of $q\ge 1$ rank-one CM modules with $\mu_R(A_i)=2$ for all $i$. Assume that
\begin{enumerate}[label=\textup{(\arabic*)}]
\item every subproduct is CM, and
\item whenever $A_i\not\simeq A_j$, there are primitive $x\in A_i$ and $y\in A_j$ with $xy\in\m(A_iA_j)$.
\end{enumerate}
Then $R$ belongs to \textup{(S)}. This applies in particular if $r(R)=2$.
\end{proposition}

\begin{proof}
Let $M=A_1$. Reorder the factors and rescale them by nonzero elements of the fraction field, rescaling $L$ accordingly. We may then write
\[
L=M^nP_0,\qquad P_0=\prod_{j>n}A_j,\qquad A_j\not\simeq M\ \ (j>n),
\]
where the empty product is $R$. The presentation~\eqref{eq:two-gen} holds for any two generators of $M$, by the same calculation with fractional ideals. Thus $D=M^*$ is CM by the depth lemma, and we may use the pencil for $M$. Put $p=n+1$. We will prove
\begin{equation}\label{eq:both-bounds}
p(d-1)-1\ \le\ \delta\ \le\ p+1 .
\end{equation}

\emph{Step 1: the lower bound.} Consider the sequence
\[
0\to M^{n-1}\xrightarrow{\ (-b,a)^t\ }(M^n)^{\oplus 2}\xrightarrow{\ (a,b)\ }M^{n+1}\to 0 .
\]
The composite is zero, the last map is onto, and the first two nonzero terms are CM by assumption. The canonical dual of the first map is the surjection $P_0^{\oplus 2}\to MP_0$ given by $(-b,a)$; indeed, the complementary products $P_0$ and $MP_0$ are reflexive and give the duals on $U$. By~\eqref{eq:cm-cokernel}, the cokernel of the first map is CM of rank one. Its surjection onto $M^{n+1}$ is an isomorphism, since the kernel is torsion and the source is torsion-free. Thus $M^{n+1}$ is CM, and Lemma~\ref{lem:lower} gives the lower bound.

\emph{Step 2: the upper bound.} Dualizing~\eqref{eq:two-gen} into $L$ gives $J=ML=M^pP_0$ as ordinary products. Multiplication therefore induces a surjection
\[
\ol M^{\otimes p}\otimes_k\bigotimes_{j>n}\ol{A_j}\longrightarrow\ol J .
\]
For each $j>n$ choose primitive $x_j\in M$ and $y_j\in A_j$ as in hypothesis~(2). For general $s$, the vectors $\ol s,\ol x_j$ are independent for every $j$. Consider the further quotient $\ol J/\sigma_s(\ol L)$, which has dimension one by Lemma~\ref{lem:koszul}. A product with any $M$-entry equal to $s$ vanishes in it. So does a product with $A_j$-entry $y_j$: expand an $M$-entry in the basis $\ol s,\ol x_j$ and use $x_jy_j\in\m(MA_j)$. Hence the product map to this quotient factors through the one-dimensional space
\[
(\ol M/k\ol s)^{\otimes p}\otimes_k\bigotimes_{j>n}\bigl(\ol{A_j}/k\ol y_j\bigr).
\]
Explicitly, let $\ell_s=(-\nu,\lambda)$ in the basis dual to $\ol a,\ol b$, and let $\ell_j$ be a fixed nonzero functional annihilating $\ol y_j$. For general $s$, the tensor
\[
h=\ell_s^{\otimes p}\otimes\bigotimes_{j>n}\ell_j
\]
and the product map to the quotient $\ol J/\sigma_s(\ol L)$ are both nonzero maps that factor through this same one-dimensional space, so their kernels coincide. Thus $h$ lies in $(\ol J)^\star$, viewed as the fixed subspace of functionals that kill the kernel of the displayed product map. Moreover $h$ annihilates $\sigma_s(\ol L)$ for general $s$. Both conditions are polynomial identities, so they hold for all $s$. This gives a polynomial vector of degree $p$ as in Lemma~\ref{lem:koszul}, and hence the upper bound.

\emph{Step 3: the equations.} Since $p\ge 2$ and $d\ge 3$, the bounds~\eqref{eq:both-bounds} force $p=2$, $d=3$ and $\delta=3$. Equality in Lemma~\ref{lem:koszul} gives $u=3$, $v=5$, and rank three at every point of the pencil. For generators $g_1,g_2,g_3$ of $D$ consider
\[
\Phi=\begin{pmatrix}ag_1 & ag_2 & ag_3\\ bg_1 & bg_2 & bg_3\end{pmatrix}.
\]
Its $2\times 2$ minors are zero in $R$. Its entries span $V$ modulo $\m^2$: if they spanned only $V_0\subsetneq V$, then $\coker\Delta_2$ would surject onto $(V/V_0)^{\oplus 2}$, contrary to Lemma~\ref{lem:lower}. Up to a scalar there is a unique linear relation among the six linear parts, and its coefficient matrix has rank two, since a relation of rank one would give a nonzero combination of columns killed by some member of the pencil.

Lift $\Phi$ to a minimal Cohen presentation $Q\twoheadrightarrow R$, where $Q$ is a complete regular local ring of dimension five and the kernel is contained in the square of its maximal ideal. In mixed characteristic, let $\ell=\charac k$; start with $W(k)[[X_1,\dots,X_5]]$, mapping the variables to minimal generators of $\m$, take a series $F$ without constant term that maps to $\ell$, and divide by $\ell-F$. This element has nonzero linear part in the ambient maximal ideal, because the coefficient of $\ell$ is one. Five entries of the lifted matrix with independent linear parts generate the maximal ideal of $Q$, so the sixth is an exact linear combination of them over $Q$. The coefficient matrix of this relation has a $2\times 2$ minor that is a unit. By invertible row and column operations it can be changed to
\[
\begin{pmatrix}0&1&0\\-1&0&0\end{pmatrix}.
\]
More explicitly, if the coefficient matrix changes from $C$ to $P_1CP_2$, change the lifted matrix $\widetilde\Phi$ to $P_1^{-t}\widetilde\Phi P_2^{-t}$. This preserves the entrywise pairing, so the entries in positions $(1,2)$ and $(2,1)$ become equal. The five remaining entries have independent linear parts in $Q$, and therefore form a regular system of parameters. The minors still vanish in $R$. Thus a ring of the displayed scroll form surjects onto $R$, and this surjection is an isomorphism by Lemma~\ref{lem:scroll-domain}, since both rings have dimension three. Taking $q=1$ gives the last assertion.
\end{proof}

We record the other application of the pencil calculation.

\begin{corollary}\label{cor:mu-I}
If $\edim(R/T)\le 1$, then $\mu_R(I)\ge 3$.
\end{corollary}

\begin{proof}
A cyclic $I$ would make $L$ free. Suppose $\mu_R(I)=2$, and take $M=I$, $D=L$ and $J=R$. Then $\sigma_s=0$, since $sL\subseteq\m$. By Corollary~\ref{cor:constant} the image of $LI$ in $V$ is exactly $V_0$. Thus $\edim(R/LI)=d-1\ge 2$, a contradiction.
\end{proof}

\begin{example}\label{ex:scroll-pencil}
For the scroll, the linear pencil in the bases just obtained is
\[
(\lambda,\nu)\longmapsto\begin{pmatrix}
\lambda & 0 & 0\\
\nu & \lambda & 0\\
0 & \nu & 0\\
0 & 0 & \lambda\\
0 & 0 & \nu
\end{pmatrix}.
\]
Its maximal minors include $\lambda^3$ and $\nu^3$, so $\delta=3$. For $p=2$, the kernel equations for $\Delta_2$ force $h_1$ to be both a multiple of the second basis vector and a multiple of the first. Hence $h_1=0$, and then $h_0=h_2=0$. This gives $\dim_k\coker\Delta_2=10-9=1$, the limiting case of both bounds.
\end{example}

% ==================================================================
\section{Universal extensions of rank-one CM modules}\label{sec:universal}
% ==================================================================

In preparation for the case $r(R)\ge 3$, we prove a vanishing criterion for a module $M$ of rank one. The idea is to choose an extension whose middle term $E$ satisfies $\Ext^1_R(E,R)=0$, so that Lemma~\ref{lem:columns} applies to the direct summands of $E$, and then to study the action of $\End_R(E)$ on the top $\ol E$. Indecomposability of the quotients $M/Rs$ will force the summands of $E$ to be isomorphic to each other (Lemma~\ref{lem:isotypic}). Finiteness of orbits of lines and planes will then force each summand to have rank one (Lemma~\ref{lem:rank-one}), and a dimension count finishes the proof.

\begin{theorem}\label{thm:ext-vanishing}
Let $M\in\CM R$ be nonfree of rank one with $MM^\dagger=L$. Assume that there is a nonempty open subset $\cU\subseteq\ol M\setminus\{0\}$ such that $M/Rs$ is indecomposable for every $s$ with $\ol s\in\cU$. Then $\Ext^1_R(M,R)=0$.
\end{theorem}

On $U$, the quotient $M/Rs$ is an invertible sheaf on the divisor of $s$, and its endomorphism ring is the ring of functions on that divisor. So the hypothesis says, roughly, that the divisor of a general section of $M$ is connected.

\subsection{Endomorphisms of the middle term}

Throughout the proof of Theorem~\ref{thm:ext-vanishing} we assume, for a contradiction, that
\[
a=\mu_R\bigl(\Ext^1_R(M,R)\bigr)>0 .
\]
For the first lemma, $M$ can be any nonfree rank-one CM module with this property. Choose an exact sequence
\begin{equation}\label{eq:universal}
0\longrightarrow R^a\xrightarrow{\ j\ }E\xrightarrow{\ \pi\ }M\longrightarrow 0
\end{equation}
whose components under $\Ext^1_R(M,R^a)=\Ext^1_R(M,R)^{\oplus a}$ are minimal generators. We call this a \emph{universal extension}. Put
\[
\cV=\ol E,\qquad\cK=\im\ol j,\qquad\cW=\ol M,\qquad\Lambda=\im\bigl(\End_R(E)\to\End_k(\cV)\bigr).
\]

\begin{lemma}\label{lem:top-algebra}
We have $E\in\CM R$ and $\Ext^1_R(E,R)=0$, and $E$ has no free summand. The map $\ol j$ is injective, and there is an exact sequence of $k$-vector spaces
\begin{equation}\label{eq:top-algebra}
0\longrightarrow k\cdot 1\longrightarrow\Lambda\xrightarrow{\ \rho\ }\Hom_k(\cK,\cW)\longrightarrow 0,\qquad\rho(f)=\ol\pi f|_{\cK}.
\end{equation}
\end{lemma}

\begin{proof}
The depth lemma gives $E\in\CM R$. Applying $\Hom_R(-,R)$ to~\eqref{eq:universal} gives the exact sequence
\[
\Hom_R(E,R)\longrightarrow R^a\longrightarrow\Ext^1_R(M,R)\longrightarrow\Ext^1_R(E,R)\longrightarrow 0 .
\]
The middle map sends the coordinate functionals to the chosen extension classes, so it is a minimal free cover. Thus $\Ext^1_R(E,R)=0$, and every map $E\to R$ kills $\cK$ on tops. Applying $\Hom_R(-,L)$ shows that every map $R^a\to L$ extends to $E$. Such maps detect every nonzero vector of $k^a$ modulo $\m$, so $\ol j$ is injective.

By Lemma~\ref{lem:depth}(3), $\Ext^1_R(M,M)=0$. Hence
\[
0\longrightarrow R\pi\longrightarrow\Hom_R(E,M)\xrightarrow{\ f\mapsto fj\ }M^{\oplus a}\longrightarrow 0
\]
is exact, and every map $E\to M$ lifts through $\pi$ to an endomorphism of $E$, since $\Ext^1_R(E,R)=0$. This gives the surjectivity of $\rho$.

If $h\colon E\to R$, then $\ol h$ factors through $\cW$, and $\ol hf$ kills $\cK$ for every $f\in\Lambda$. Since $\rho$ is onto and $\cK\neq 0$, we get $\ol h=0$. Thus $E$ has no free summand. In particular, any two lifts of a map $E\to M$ have the same action on $\cV$, since their difference factors through $R^a$. Lifting therefore gives a surjection $\Hom_R(E,M)\to\Lambda$, and the last exact sequence gives $\dim_k\Lambda\le 1+a\dim_k\cW$. The identity lies in $\ker\rho$, so surjectivity of $\rho$ proves~\eqref{eq:top-algebra}.
\end{proof}

\begin{lemma}\label{lem:isotypic}
Under the hypotheses of Theorem~\ref{thm:ext-vanishing}, $E\simeq P^{\oplus n}$ for an indecomposable module $P$.
\end{lemma}

\begin{proof}
\emph{Local subalgebras.} Fix $s$ with $\ol s\in\cU$ and put $F=\pi^{-1}(Rs)$. Since $Rs$ is free, the sequence $0\to R^a\to F\to Rs\to 0$ splits, and $F\simeq R^{a+1}$. Let $\Lambda_s\subseteq\Lambda$ be the image on $\cV$ of the endomorphisms of $E$ that preserve $F$. They descend to $E/F=M/Rs$, and every endomorphism of $E/F$ lifts to one of them, since $\Ext^1_R(E,F)=0$. Two lifts differ by a map through $F$, which vanishes on tops by Lemma~\ref{lem:top-algebra}. Thus $\Lambda_s$ is a quotient of the local endomorphism ring of $M/Rs$, so it is local with residue field~$k$.

\emph{They are large.} We claim that $\rho(\Lambda_s)$ contains $\Hom_k(\cK,k\ol s)$. By the proof of Lemma~\ref{lem:top-algebra}, restriction $\Hom_R(E,M)\to M^{\oplus a}$ is onto. Hence, for any prescribed map $\cK\to k\ol s$, we may choose $g\colon E\to M$ that induces it on $\cK$ and satisfies $gj(R^a)\subseteq Rs$. In fact $g(F)\subseteq Rs$. To see this, localize at a height-one prime $\p$ and split the extension as
\[
E_\p=j(R^a_\p)\oplus\sigma(M_\p),\qquad F_\p=j(R^a_\p)\oplus\sigma(R_\p s).
\]
The composite $g_\p\sigma$ acts by a scalar in $R_\p$, so $g_\p(F_\p)\subseteq R_\p s$, and the inclusion follows because $Rs$ is reflexive. Lifting $g$ through $\pi$ now gives an endomorphism of $E$ that preserves $F$, which proves the claim.

\emph{Counting simple modules.} The nonempty open set $\cU$ spans $\cW$. By~\eqref{eq:top-algebra}, the subalgebras $\Lambda_s$ together span $\Lambda$ as a vector space. Each $\Lambda_s$ is spanned by its identity and nilpotent elements, since its radical is nilpotent. We explain why this forces $E$ to be a sum of copies of a single indecomposable. Write $E=\bigoplus_{i=1}^hP_i^{\oplus n_i}$ with the $P_i$ indecomposable and pairwise non-isomorphic. The kernel of $\End_R(E)\to\Lambda$ lies in the Jacobson radical, by Nakayama's lemma. By the Krull--Schmidt theorem and since $k$ is algebraically closed,
\[
\Lambda/\rad\Lambda\simeq\prod_{i=1}^h\Mat_{n_i}(k).
\]
The map taking the traces of all diagonal blocks is a surjection $\Lambda\to k^h$, since the diagonal matrix units give the standard basis. On each $\Lambda_s$ its image is contained in the line $k(n_1,\dots,n_h)$, because nilpotent elements have trace zero. The same then holds on the span of the $\Lambda_s$, which is $\Lambda$, so $h=1$. This argument works even if some of the $n_i$ vanish in $k$.
\end{proof}

\subsection{The rank of the summand}

Fix $P$ and $n$ as in Lemma~\ref{lem:isotypic}, and put
\[
h=\rank P,\quad w=\mu_R(P)-h,\quad T_0=\ol P,\quad A=\im\bigl(\End_R(P)\to\End_k(T_0)\bigr),\quad\fJ=\rad A .
\]
Here $w\ge 1$, since $P$ is not free, and $A/\fJ=k$, since $A$ is a finite-dimensional local $k$-algebra and $k$ is algebraically closed. We regard $T_0$ as a left $A$-module by evaluation. From~\eqref{eq:universal} and Lemma~\ref{lem:top-algebra} we have
\begin{equation}\label{eq:dimensions}
\cV=T_0^{\oplus n},\qquad\Lambda=\Mat_n(A),\qquad a=nh-1,\qquad\dim_k\cW=nw+1 .
\end{equation}

\begin{lemma}\label{lem:submodules}
Let $S\subseteq T_0$ be an $A$-submodule of dimension at least $w+1$. Then $\ol\pi(S^{\oplus n})=\cW$. There are only finitely many such submodules $S$.
\end{lemma}

\begin{proof}
If $S^{\oplus n}\cap\cK=0$, the first assertion follows from $n(w+1)\ge\dim_k\cW$. Otherwise choose $0\neq z$ in the intersection. By~\eqref{eq:top-algebra}, $\ol\pi(\Lambda z)=\cW$, and since $S^{\oplus n}$ is $\Lambda$-stable the assertion follows in this case as well.

For finiteness, let $l=\dim_kS$, and put a basis $s_1,\dots,s_l$ of $S$ into a single column $v$ of $T_0^{\oplus l}$. Evaluating maps $P^{\oplus l}\to E$ on $v$ gives exactly $S^{\oplus n}$ on tops, since these maps induce all $n\times l$ matrices over $A$. Composing with $\pi$ gives $\cW$, and $MM^\dagger=L$ then gives the surjectivity of~\eqref{eq:evaluation}. Lemma~\ref{lem:columns} applies, since $P$ is a summand of $E$, and it gives only finitely many orbits of the line $kv$. The $A$-span of the entries of $v$ is invariant under invertible matrices over $A$ and under rescaling of $v$, and this span is exactly $S$. Finally, only finitely many values of $l$ are possible, since $S\subseteq T_0$.
\end{proof}

\begin{lemma}\label{lem:rank-one}
We have $h=1$.
\end{lemma}

\begin{proof}
Suppose $h>1$, and write $T_i=\fJ^iT_0$ for $i\ge 0$.

\emph{Step 1: the layers.} If $\dim_kT_i\ge w+2$, then $\dim_kT_i/T_{i+1}=1$. Indeed, every hyperplane of $T_i$ containing $T_{i+1}$ is an $A$-submodule, since $A/\fJ=k$. If the layer had dimension at least two, there would be infinitely many such hyperplanes, contradicting Lemma~\ref{lem:submodules}. A nonzero $T_i$ has a nonzero layer, by nilpotence. Since $\dim_kT_0=h+w$, the first $h-1$ layers are one-dimensional, and $S=T_{h-1}$ has dimension $w+1$.

\emph{Step 2: $S$ needs at least two generators.} We claim that $t:=\dim_kS/\fJ S\ge 2$. First, every $x\in\fJ$ satisfies $x^h=0$ on $T_0$. To see this, lift $x$ to an endomorphism of $P$ and take its characteristic polynomial, of degree $h$, over the fraction field. Its coefficients lie in $R$, by localization at height-one primes and normality. The Cayley--Hamilton identity holds on $P$, because $P$ is torsion-free. Reducing the polynomial modulo $\m$ gives a monic polynomial of degree $h$ that annihilates $x$. Since $x$ is nilpotent, its minimal polynomial is a power of the variable, of degree at most $h$.

If $t=1$, the first $h$ layers are one-dimensional, and $T_h\neq 0$ since $\dim_kS=w+1\ge 2$. For each $0\le i<h$, the elements of $\fJ$ that act by zero from $T_i/T_{i+1}$ to $T_{i+1}/T_{i+2}$ form a proper linear subspace of $\fJ$, because $\fJ T_i=T_{i+1}$. Choose $x\in\fJ$ outside their union. The composite of these $h$ maps is nonzero, since all intermediate spaces are one-dimensional. This contradicts $x^h=0$.

\emph{Step 3: a family of planes.} Choose $s=(s_1,\dots,s_t)^t$ lifting a basis of $S/\fJ S$, and choose $z\in T_0\setminus\fJ T_0$. For $0\neq c\in k^t$ consider the two columns of $T_0^{\oplus 2t}$
\[
u_c=\begin{pmatrix}cz\\ s\end{pmatrix},\qquad v=\begin{pmatrix}s\\ 0\end{pmatrix}.
\]
As in Lemma~\ref{lem:submodules}, evaluation on $s$ by maps $P^{\oplus t}\to M$ gives all of $\cW$, since the $s_i$ generate $S$ over $A$. We may therefore prescribe the value on $v$ using the first $t$ positions, and correct the value on $u_c$ using the last $t$ positions. Thus~\eqref{eq:evaluation} is surjective for these columns, because $MM^\dagger=L$. Lifting them arbitrarily to a map $R^2\to P^{\oplus 2t}$, Lemma~\ref{lem:columns} gives only finitely many orbits of the planes they span.

On the other hand, on each plane the line $kv$ is the kernel of reduction modulo $(\fJ T_0)^{\oplus 2t}$, since $S\subseteq\fJ T_0$. If $G\in\GL_{2t}(A)$ sends the plane for $c$ to the plane for $c'$, we therefore have
\[
Gv=\lambda v,\qquad Gu_c=\alpha u_{c'}+\beta v\qquad(\lambda,\alpha\in k^\times,\ \beta\in k).
\]
Reducing the first equality modulo $\fJ S$ shows that the matrix of $G$ over $A/\fJ$ has first $t$ columns $\lambda e_1,\dots,\lambda e_t$, by independence of the $s_i$ modulo $\fJ S$. Reducing the second equality modulo $\fJ T_0$ then gives $\lambda c=\alpha c'$, since $z\notin\fJ T_0$. So the orbit of the plane recovers the line $kc$. Since $t\ge 2$ there are infinitely many such lines, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ext-vanishing}]
We still assume $a>0$. By Lemma~\ref{lem:rank-one}, $E=P^{\oplus n}$ for a module $P$ of rank one, with $n=a+1\ge 2$. Since $\End_R(P)=R$, \eqref{eq:top-algebra} and~\eqref{eq:dimensions} give
\[
n^2=1+(n-1)\dim_k\cW,\qquad\text{hence}\qquad\dim_k\cW=n+1\quad\text{and}\quad\mu_R(P)=2 .
\]

\emph{$M$ is a power of $P$.} Taking determinants in~\eqref{eq:universal} on $U$ identifies $M$ with $P^{[n]}$. Explicitly, $\pi(y)$ corresponds to the determinant of the $n-1$ columns of $j$ followed by $y$. This map is an isomorphism on $U$, by local splitting, and hence everywhere by Lemma~\ref{lem:depth}. Every such determinant lies in the ordinary product $P^n$. Since $\pi$ is onto, this proves $P^{[n]}\subseteq P^n$, so $M=P^{[n]}=P^n$ under this identification. By counting dimensions, multiplication gives an isomorphism $\Sym^n_k\ol P\simeq\cW$.

\emph{A decomposable quotient.} Choose a binary form in $\cU$ with $n$ distinct linear factors. Such forms make up a nonempty open set, because $k$ is algebraically closed and the discriminant does not vanish identically. Lift the factors to $p_1,\dots,p_n\in P$ and put $s=\prod_ip_i$. Any two of the $p_i$ generate $P$, by Nakayama's lemma. The map
\[
\bigoplus_iP/Rp_i\longrightarrow M/Rs,\qquad(y_i)_i\longmapsto\sum_iy_i\prod_{j\neq i}p_j
\]
is an isomorphism on $U$: in a local basis of $P$ at most one factor can be a nonunit, and only the corresponding summand can be nonzero. All modules involved have depth at least $d-1$, by the depth lemma, so the map is an isomorphism by Lemma~\ref{lem:depth}. Every summand is nonzero, since $P$ is not free. So $M/Rs$ is decomposable, which contradicts the choice of $\cU$ and proves the vanishing.
\end{proof}

% ==================================================================
\section{The canonical module in type at least three}\label{sec:factor}
% ==================================================================

From here through Section~\ref{sec:surface} we assume $\mu_R(L)\ge 3$. In this section we show
\[
\Ext^1_R(L,R)=0,\qquad\edim(R/T)\le 1 .
\]
The difficulty is that $L/Rs$ may be decomposable, so that Theorem~\ref{thm:ext-vanishing} does not apply to $L$ directly. We split $L$ into factors along the components of a divisor (Lemma~\ref{lem:factorization}), and show that two different factors would put us in the situation of Proposition~\ref{prop:scroll} (Lemma~\ref{lem:two-factors}). Since the scroll has type two, there is only one factor.

\begin{lemma}\label{lem:factorization}
After rescaling $L$, there is an ordinary factorization $L=A_1\cdots A_q$ into nonfree rank-one CM modules with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every subproduct is CM, and $\Ext^1_R(A_i,R)=0$ for all $i$.
\item There are primitive $a_i\in A_i$ such that for $i\neq j$ we have an exact sequence
\[
0\to R\xrightarrow{\ (a_i,\,a_j)^t\ }A_i\oplus A_j\xrightarrow{\ (a_j,\,-a_i)\ }A_iA_j\to 0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{A divisor with many components.} For a primitive $s\in L$, the number of indecomposable summands of $L/Rs$, counted with multiplicity, is at most $\mu_R(L)-1$. Choose $s$ for which this number $q$ is as large as possible. Divide $L$ by $s$, so that $s=1$, and write $L/R=\bigoplus_{i=1}^qQ_i$ with $Q_i$ indecomposable. For $S\subseteq\{1,\dots,q\}$, let $A_S$ be the inverse image in $L$ of $Q_S=\bigoplus_{i\in S}Q_i$. Put $A_i=A_{\{i\}}$ and $a_i=1$.

\emph{The modules $A_S$ are CM.} The exact sequence $0\to R\to L\to L/R\to 0$ gives a surjection $L\to\Ext^1_R(L/R,L)$ and the vanishing of the higher Ext groups. The connecting map $L\to\Ext^1_R(Q_S,L)$ for $0\to R\to A_S\to Q_S\to 0$ is obtained by projecting onto a direct summand. Hence $\Ext^{>0}_R(A_S,L)=0$, and $A_S$ is CM. Also $\mu_R(A_S)=1+\mu_R(Q_S)$, since $1$ is primitive in $L$, so every nonempty $S$ gives a nonfree module.

\emph{Products.} On $U$ the module $L/R$ is locally cyclic, so at any given prime at most one $Q_i$ is nonzero after localization. Thus $\prod_{i\in S}A_i$ equals $A_S$ on $U$, and it is contained in $A_S$ globally, by reflexivity. It contains each $A_i$ with $i\in S$, since all factors contain $1$, and the sum of these is $A_S$ for $S\neq\emptyset$. This proves equality for all $S$, with the empty product interpreted as $R$. In particular $A_S^\dagger$ is the complementary product, by reflexivity, so $A_SA_S^\dagger=L$. Part~(2) follows from $A_i\cap A_j=R$ and $A_i+A_j=A_iA_j$.

\emph{Vanishing of $\Ext^1$.} Fix $i$ and put $A=A_i$ and $B=\prod_{j\neq i}A_j$. Thus $AB=A+B=L$, and $B/R$ has $q-1$ indecomposable summands. For $t\in A$ consider
\[
\Phi_t\colon A\oplus B\longrightarrow L,\qquad(v,w)\longmapsto v+tw .
\]
At $t=1$ this map is onto and $t$ is primitive in $L$. On tops, the first block of $\Phi_t$ is fixed, the second is linear in $\ol t$, and the class of $t$ in $\ol L$ is linear in $\ol t$. By Nakayama's lemma both properties therefore hold for every lift of every vector in a nonempty open subset of $\ol A$ containing $\ol 1$. For such a lift, $A+tB=L$ and $A\cap tB=Rt$. For the intersection, localize at $\p\in U$ and write $A_\p=gR_\p$, $B_\p=g'R_\p$, $1=c\,g'$ and $t=e\,g$. Surjectivity gives $(c,e)=R_\p$. If $c$ is a unit, then $B_\p=R_\p$; if $e$ is a unit, then $A_\p=tR_\p$. In either case $A_\p\cap tB_\p=tR_\p$, and this suffices, since $Rt$ is reflexive. Consequently $\Phi_t$ induces an isomorphism
\[
(A/Rt)\oplus(B/R)\xrightarrow{\ \sim\ }L/Rt .
\]
The first summand is nonzero, since $A$ is not free. As $t$ is primitive in $L$, the maximality of $q$ forces $A/Rt$ to be indecomposable. Theorem~\ref{thm:ext-vanishing} now gives $\Ext^1_R(A,R)=0$, which proves~(1).
\end{proof}

\begin{lemma}\label{lem:two-factors}
Let $A=A_i$ and $B=A_j$ with $i\neq j$ in Lemma~\ref{lem:factorization}. Then $\mu_R(A)=\mu_R(B)=2$. If $A\not\simeq B$, there are primitive $x\in A$ and $y\in B$ with $xy\in\m AB$.
\end{lemma}

\begin{proof}
Put $C=AB$, $a_0=a_i$ and $b_0=a_j$. The sequence in Lemma~\ref{lem:factorization}(2) is a universal extension of $C$ with one copy of $R$. Indeed, dualizing into $R$ shows that its class generates $\Ext^1_R(C,R)$, since $\Ext^1_R(A\oplus B,R)=0$; and this class is nonzero, since $A\oplus B$ has no free summand. Lemma~\ref{lem:top-algebra}, which used no assumption on quotients by sections, therefore applies. Evaluation at $(\ol a_0,\ol b_0)$ identifies the image of $\End_R(A\oplus B)$ on the top with $\ol A\oplus\ol B$ as vector spaces. Indeed, \eqref{eq:top-algebra} gives all values modulo the line $k(\ol a_0,\ol b_0)$, and its kernel consists of the scalar matrices. If $A\simeq B$, this image is $\Mat_2(k)$, since $\End_R(A)=R$, so both generator numbers equal two.

Now suppose $A\not\simeq B$. Define subspaces of the tops
\[
X=\{\,\ol{f(b_0)} : f\colon B\to A\,\}\subseteq\ol A,\qquad Y=\{\,\ol{g(a_0)} : g\colon A\to B\,\}\subseteq\ol B .
\]
The evaluation isomorphism, applied to the four matrix blocks, gives $\ol A=k\ol a_0\oplus X$ and $\ol B=k\ol b_0\oplus Y$. Every composite $fg$ or $gf$ lies in $\m$, since a unit would give an isomorphism $A\simeq B$. Consequently $\ol f$ kills $Y$, $\ol g$ kills $X$, and $XY=0$ in $\ol C$; for the last equality, use that $f$ and $g$ are multipliers, so $f(b_0)g(a_0)=(fg)a_0b_0$. The presentation of $C$ gives
\[
\ol C=\ol b_0\ol A\oplus\ol a_0Y .
\]
Let $t=\dim_kX\ge 1$, and choose $a_1,\dots,a_t$ lifting a basis of $X$. For $0\neq c=(c_1,\dots,c_t)\in k^t$, take the two columns of $H=A^{\oplus(t+1)}\oplus B$
\[
u=(a_0,a_1,\dots,a_t,0)^t,\qquad v_c=(0,\tilde c_1a_0,\dots,\tilde c_ta_0,b_0)^t .
\]
Evaluating maps $H\to C$ on them gives all of $\ol C^{\oplus 2}$. Use multipliers in $B$ on the $A$-summands to prescribe the first value, since the $a_i$ generate $A$. At an index $i\ge 1$ with $c_i\neq 0$, changing the multiplier by a lift of an element of $Y$ preserves that value, since $XY=0$, and adds any desired element of $\ol a_0Y$ to the second value. The last summand supplies $\ol b_0\ol A$ independently. Since $CC^\dagger=L$, Lemma~\ref{lem:columns} gives only finitely many orbits of the planes spanned by $\ol u$ and $\ol v_c$.

To recover the parameter $c$, let an automorphism induce $G$ on the top and send the plane for $c$ to the plane for $c'$. Modulo $X^{\oplus(t+1)}\oplus Y$, its matrix is block diagonal, $\operatorname{diag}(C_0,d_0)$ with $d_0\neq 0$, since $G$ is invertible and the maps between $A$ and $B$ have images in $X$ and $Y$ on tops. Thus $G$ preserves the condition that the last coordinate vanish modulo $Y$, and on either plane this condition cuts out the line $k\ol u$. Hence
\[
G\ol u=\lambda\ol u,\qquad G\ol v_c=\alpha\ol u+\beta\ol v_{c'}\qquad(\lambda,\beta\in k^\times).
\]
The $A$-to-$A$ block already acts by $C_0$ before passing to the quotient, since $\End_R(A)=R$. The first equality forces $C_0=\lambda\cdot 1$, by independence of $\ol a_0,\dots,\ol a_t$. In the second equality, reduce the $A$-coordinates modulo $X$ and omit coordinate zero; we obtain $\lambda c=\beta c'$. By finiteness, $t=1$. Exchanging $A$ and $B$ gives $\dim_kY=1$, and the last assertion follows from $XY=0$.
\end{proof}

\begin{proposition}\label{prop:type-three}
If $r(R)\ge 3$, then
\[
\Ext^1_R(L,R)=0,\qquad\depth_RI\ge 3,\qquad\edim(R/T)\le 1,\qquad\mu_R(I)\ge 3 .
\]
\end{proposition}

\begin{proof}
If $q\ge 2$ in Lemma~\ref{lem:factorization}, then Lemma~\ref{lem:two-factors} gives all the hypotheses of Proposition~\ref{prop:scroll}. This would give a ring in (S), of type two. Hence $q=1$, and Lemma~\ref{lem:factorization}(1) gives $\Ext^1_R(L,R)=0$.

Dualizing a minimal presentation of $L$ gives an exact sequence $0\to I\to R^r\to(\Omega_RL)^*\to 0$, where $r=\mu_R(L)$. The depth bound follows from Lemma~\ref{lem:depth}(1).

Let $a_1,\dots,a_r$ be minimal generators of $L$. For $z\in\m$ consider
\[
f_z\colon R\longrightarrow H=R\oplus L^{\oplus r},\qquad 1\longmapsto(z,a_1,\dots,a_r)^t .
\]
We have $\Ext^1_R(H,R)=0$. The canonical dual of $f_z$ is onto, by the choice of the $a_i$, and every map $H\to R$ sends $f_z(1)$ into $\m$, since $LI\subseteq\m$. So if the cokernels for $z$ and $z'$ are isomorphic, Lemma~\ref{lem:columns} gives $gf_z=f_{z'}u$ for an automorphism $g$ of $H$ and a unit $u$. The $R$-to-$R$ entry $p$ of $g$ is a unit, since all maps $L\to R$ vanish on tops. Taking first coordinates gives $pz\equiv uz'\pmod{T}$. Distinct lines in $\m/(\m^2+T)$ therefore give non-isomorphic CM modules of the same rank, which proves the bound on the embedding dimension. Finally apply Corollary~\ref{cor:mu-I}.
\end{proof}

% ==================================================================
\section{Restriction to a canonical divisor}\label{sec:restriction}
% ==================================================================

We keep $\mu_R(L)\ge 3$. In this section we cut $R$ by a general canonical divisor and use finite CM type over $R$ to control maps over the resulting Gorenstein ring. The outcome is $d=3$ (Proposition~\ref{prop:dim-three}).

\medskip\noindent\textbf{Setup.} Choose $b\in I$ lifting a general element of $\ol I$, and put
\[
B=R/bL,\qquad\n=\m B,\qquad N=I/bR .
\]
The ring $B$ is Gorenstein of dimension $d-1$, since $bL$ is a canonical ideal \cite[Proposition~9.8]{LW}. Applying $\Hom_R(L,-)$ to $0\to L\xrightarrow{b}R\to B\to 0$ gives $N\simeq\Hom_R(L,B)$, since $\End_R(L)=R$ and $\Ext^1_R(L,L)=0$. Thus $N$ has depth at least two, by Lemma~\ref{lem:depth}(1) over $B$ with $L\otimes_RB$ as source. It is locally free of rank one away from $\n$, since $L$ is so on $U$. As $b$ is primitive, $\mu_B(N)=\mu_R(I)-1\ge 2$, so $N$ is not free. Applying Lemma~\ref{lem:rank-test} with $M=I$ and $D=L$ gives
\begin{equation}\label{eq:divisor-condition}
\lambda u\in\n\Hom_B(Z,N)\qquad(Z\in\CM B,\ \lambda\colon Z\to\n,\ u\in N).
\end{equation}
This condition comes from finite CM type over $R$; we make no finiteness assumption on $\CM B$. In dimension at least four we only need to keep the condition for one element $u$ through a sequence of hyperplane sections. In dimension three we use it for all $u$.

\subsection{Passing to a regular element}

The following lemma keeps track of a single element under restriction. We take a double dual, because the depth may drop to one.

\begin{lemma}\label{lem:hyperplane}
Let $(A,\q,k)$ be a complete Cohen--Macaulay local ring, $x\in\q\setminus\q^2$ a nonzerodivisor, $A'=A/xA$ and $\q'=\q A'$, and assume $\dim A'\ge 3$. Let $M$ have depth at least two and be locally free of rank one away from $\q$. Set $Y=M/xM$ and $M'=Y^{**}$, with duals taken over $A'$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $M'$ has depth at least two and is locally free of rank one away from $\q'$. If $M$ is not free, then neither is $M'$.
\item Fix $u\in M$ and write $u'$ for its image in $M'$. If $\lambda u\in\q\Hom_A(Z,M)$ for all $Z\in\CM A$ and all $\lambda\colon Z\to\q$, then the same holds for $A'$, $M'$ and $u'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The map $Y\to M'$ is an isomorphism away from $\q'$, and $\depth M'\ge 2$ by Lemma~\ref{lem:depth}. Since $M$ is reflexive, it embeds into a free module, so $x$ is $M$-regular. Thus $\depth Y\ge 1$, and the map $Y\to M'$ is injective.

Suppose $M'\simeq A'$. Then $0\to Y\to A'\to C\to 0$ is exact with $C$ of finite length. Since $\depth A'\ge 3$, we have $\Ext^i_{A'}(C,A')=0$ for $i=0,1,2$, by the depth criterion. It follows that $Y^*\simeq A'$ and $\Ext^1_{A'}(Y,A')=0$. A free resolution of $M$ stays exact in positive degrees after reduction by $x$, since $x$ is $M$-regular. Hence $\Ext^1_A(M,A')=\Ext^1_{A'}(Y,A')=0$. Applying $\Hom_A(M,-)$ to $0\to A\xrightarrow{x}A\to A'\to 0$ shows that multiplication by $x$ is surjective on $\Ext^1_A(M,A)$, so this module vanishes by Nakayama's lemma. The same sequence gives $M^*/xM^*\simeq Y^*\simeq A'$, so $M^*$ is cyclic. A surjection $A\to M^*$ is an isomorphism away from $\q$, hence an isomorphism by Lemma~\ref{lem:depth}. Reflexivity gives $M\simeq A$.

(2) Given $Z'\in\CM A'$, take a minimal free cover $P\to Z'$ over $A$. Its kernel $Z$ lies in $\CM A$ and in $\q P$. Lift $\lambda'\colon Z'\to\q'$ to a row $v\colon P\to A$ with entries in $\q$. Then $\lambda(z)=v(z)/x$ defines a map $Z\to\q$, since $v(Z)\subseteq xA\cap\q^2$ and $x\notin\q^2$. The map
\[
\Hom_A(Z,M)\longrightarrow\Hom_{A'}(Z',M'),\qquad g\longmapsto\bigl(z'\mapsto\text{image of }g(xp)\text{ in }M'\bigr),
\]
uses any lift $p\in P$ of $z'$. It is well defined, since $xP\subseteq Z$, and changing $p$ by an element of $Z$ changes $g(xp)$ by a multiple of $x$. It sends $\lambda u$ to $\lambda'u'$, as required.
\end{proof}

\begin{proposition}\label{prop:dim-three}
We have $d=3$ and $I\in\CM R$.
\end{proposition}

\begin{proof}
Suppose $d\ge 4$. Since $B/(T/bL)=R/T$ has embedding dimension at most one and $\edim B\ge 3$, we can choose $a\in L$ and $i\in I$ such that $\xi=ai\bmod bL$ lies in $\n\setminus\n^2$. Multiplication by $a$ defines a map $N\to B$ sending $i+bR$ to $\xi$.

\emph{Cutting down.} Cut $B$ successively by $\dim B-3$ regular elements as in Lemma~\ref{lem:hyperplane}, keeping $\xi$ nonzero modulo the square of the current maximal ideal. At each step choose a linear part outside the line of $\xi$ and outside the images of the finitely many associated primes; these images are proper subspaces by Nakayama's lemma, since the current ring has positive depth. Write $(C,\p)$ for the resulting three-dimensional ring, $M$ for the resulting module, and $u$ for the image of $i+bR$. When $\dim B=3$ no cut is needed.

By Lemma~\ref{lem:hyperplane}, $M$ is not free, has depth at least two, and is locally free of rank one away from $\p$. At each step, reducing the current map to the ring gives an element of $Y^*$, and evaluation at that element defines a map $Y^{**}\to A'$ compatible with $u\mapsto u'$. Thus the map induced by $a$ gives a map $M\to C$ sending $u$ to the image of $\xi$. Its image lies in $\p$, since a surjection would split and $\End_C(M)=C$ is local. Hence $u\notin\p M$.

\emph{The contradiction.} Take a minimal presentation $0\to Z\to C^s\to M\to 0$ with generators $m_1,\dots,m_s$. Then $Z\in\CM C$ by the depth lemma. Also $s\ge 2$, since a surjection $C\to M$ would be an isomorphism away from $\p$, and hence everywhere by Lemma~\ref{lem:depth}. By Lemma~\ref{lem:depth}(3),
\[
\Hom_C(Z,M)=M^{\oplus s}/C(m_1,\dots,m_s).
\]
The coordinate maps $\lambda_j\colon Z\to C$ land in $\p$. By~\eqref{eq:divisor-condition} and Lemma~\ref{lem:hyperplane}(2), each $\lambda_ju$ is zero in the top of this Hom module. Thus the $s$ vectors in $\ol M^{\oplus s}$ that have $\ol u$ in a single position all lie in the line $k(\ol m_1,\dots,\ol m_s)$. But they are linearly independent, a contradiction. This proves $d=3$, and Proposition~\ref{prop:type-three} now gives $I\in\CM R$.
\end{proof}

% ==================================================================
\section{The surface section and the canonical double cover}\label{sec:surface}
% ==================================================================

We keep $B=R/bL$ and $N=I/bR$ as in Section~\ref{sec:restriction}. Now $B$ is a two-dimensional Gorenstein ring and $N\in\CM B$. In this section we identify $B$ with a quadratic cone (Proposition~\ref{prop:surface} and Corollary~\ref{cor:A1}), show that the reflexive square of $L$ is free (Proposition~\ref{prop:square}), and then recover $R$ as the even part of a regular double cover. We write $(-)^*$ for the dual over the ring of the module in question, and put
\[
J=I^\dagger=L^{[2]},\qquad D=J^*=I^{[2]}=\Hom_R(L,I).
\]
These equalities follow by checking the fractional ideals on $U$. Applying $\Hom_R(I,-)$ to $0\to L\xrightarrow{b}R\to B\to 0$ and using $\Ext^1_R(I,L)=0$ gives
\begin{equation}\label{eq:N-dual}
N^*=\Hom_B(N,B)\simeq L/bJ,\qquad\tr_BN=T/bL .
\end{equation}
Indeed, every map $I\to B$ lifts to a multiplier in $L$, and therefore kills $bR$; evaluating on $I$ gives the trace formula.

\subsection{Two syzygies over the surface}

\begin{proposition}\label{prop:surface}
We have $\mu_B(N)=2$, $N\simeq N^*$, $\edim B=3$ and $\tr_BN=\n$. In particular $\mu_R(I)=3$ and $LI=\m$.
\end{proposition}

\begin{proof}
\emph{A consequence of~\eqref{eq:divisor-condition}.} Let $0\to Z\to P\to Q\to 0$ be a minimal free presentation over $B$ with $Z\in\CM B$. The coordinate maps $Z\to B$ have image in $\n$. By~\eqref{eq:divisor-condition}, the image of $\Hom_B(P,N)$ in $\Hom_B(Z,N)$ lies in $\n\Hom_B(Z,N)$. Consequently, on tops,
\begin{equation}\label{eq:tops}
\ol{\Hom_B(Z,N)}\simeq\ol{\Ext^1_B(Q,N)} .
\end{equation}

\emph{Step 1: $Q=N$.} Write $s=\mu_B(N)\ge 2$. We compute $E=\Ext^1_B(N,N)$ directly. Put $H=\Hom_B(Z,N)$. Since $\End_B(N)=B$, there is an exact sequence
\[
0\longrightarrow B\longrightarrow N^{\oplus s}\longrightarrow H\longrightarrow E\longrightarrow 0 .
\]
Here $E$ has finite length, by local freeness, and $H$ is CM by Lemma~\ref{lem:depth}(1). Write $K$ for the image of $N^{\oplus s}\to H$. Applying $\Hom_B(-,B)$ to the two short exact sequences, and using the vanishing of positive Ext from $N$ and $H$ into $B$, gives
\[
\Ext^2_B(E,B)\simeq\Ext^1_B(K,B)\simeq\coker\bigl((N^*)^{\oplus s}\to B\bigr)=B/\tr_BN=R/T .
\]
Indeed, the first map of the original sequence sends $1$ to the tuple of minimal generators of $N$. The functor $\Ext^2_B(-,B)$ is a duality on modules of finite length that takes $k$ to $k$, so it exchanges tops and socles. The nonzero Artinian local ring $R/T$ has embedding dimension at most one. Its socle is one-dimensional, since its maximal ideal is principal and its last nonzero power is the socle (the case of a field is immediate). Thus $\mu_B(E)=1$, so $H$ is cyclic by~\eqref{eq:tops}.

Away from $\n$, the module $H$ is locally free of rank $s-1$. Hence $s=2$, and a surjection $B\to H$ is an isomorphism by Lemma~\ref{lem:depth}. Its generator $Z\to N$ is an isomorphism away from $\n$ between locally free modules of rank one, hence an isomorphism. Also $Z\simeq N^*$. Indeed, if $p,q$ generate $N$, the map $N^*\to B^2$ given by $f\mapsto(-f(q),f(p))^t$ identifies $N^*$ with the kernel away from $\n$, and we apply Lemma~\ref{lem:depth} again. Here the composite $N^*\to B^2\to N$ vanishes, because it vanishes away from $\n$ and $N$ has no nonzero submodule of finite length. We have obtained $N\simeq N^*$ and an exact sequence
\[
0\longrightarrow N\longrightarrow B^2\longrightarrow N\longrightarrow 0 .
\]

\emph{Step 2: $Q=\n$.} Take $Q=\n$, so $Z=\Omega^2_Bk$, and let $e=\edim B$. Since $\Ext^1_B(k,N)=0$, the preceding sequence gives an injection $\Ext^2_B(k,N)\hookrightarrow\Ext^2_B(k,B^2)=k^2$. The module $\Hom_B(Z,N)$ is locally free of rank $e-1$ away from $\n$. Thus~\eqref{eq:tops} gives
\[
e-1\le\mu_B(\Hom_B(Z,N))=\dim_k\Ext^1_B(\n,N)=\dim_k\Ext^2_B(k,N)\le 2 .
\]
Since $N$ is not free, $B$ is singular and $e\ge 3$. As in Step~1, equality gives $\Hom_B(Z,N)\simeq B^2$. Evaluation $Z\to\Hom_B(\Hom_B(Z,N),N)$ is an isomorphism away from $\n$, and therefore globally, so $Z\simeq N^{\oplus 2}$. The coordinate images of $Z\to B^3$ generate $\n$. Indeed, they lie in $\n$ by minimality, and they contain every minimal generator $x_i$ of $\n$, through the relations $x_ie_j-x_je_i$ for $i\neq j$. Hence $\n\subseteq\tr_BN$, with equality since $N$ has no free summand. Formula~\eqref{eq:N-dual} gives $LI=\m$, and $\mu_R(I)=\mu_B(N)+1=3$.
\end{proof}

\begin{corollary}\label{cor:A1}
There is a complete regular local ring $P$ with parameters $x,y,z$ such that $B\simeq P/(xz-y^2)$. In the equicharacteristic case, this is the surface singularity $k[[x,y,z]]/(xz-y^2)$ of type $A_1$.
\end{corollary}

\begin{proof}
An isomorphism $N\simeq N^*$ gives a pairing on $N$ that is symmetric away from $\n$, by rank one, and hence symmetric over $B$. For generators $p,q$ of $N$, its values $p^2,pq,q^2$ generate the trace $\n$. They satisfy $(p^2)(q^2)=(pq)^2$, by the same rank-one calculation, since $B$ has no nonzero submodule of finite length. Lift these three generators to parameters $x,y,z$ of a minimal Cohen presentation $P\twoheadrightarrow B$, as in Step~3 of the proof of Proposition~\ref{prop:scroll}. If $R$ has mixed characteristic, one may use the composite $W(k)\to R\to B$ as coefficient map; it need not be injective into $B$. Then $P/(xz-y^2)$ surjects onto $B$. Its associated graded ring is $k[X,Y,Z]/(XZ-Y^2)$, since $\gr P$ is a polynomial ring and initial forms multiply. This is a domain, as one sees by sending $X,Y,Z$ to $s^2,st,t^2$ and reducing the exponent of $Y$ to at most one. Hence the source is a domain of dimension two, and the surjection is an isomorphism by dimension.
\end{proof}

\subsection{The square of the canonical module}

For the lifting argument only the statements about modules in Proposition~\ref{prop:surface} are needed. We lift an isomorphism $N^*\simeq N$ to a map $L\to I$. If $L^{[2]}$ is not free, its dual $D$ has two generators, and we use the pencil calculation of Section~\ref{sec:scroll} to rule this out.

\begin{proposition}\label{prop:square}
We have $L^{[2]}\simeq R$.
\end{proposition}

\begin{proof}
\emph{A section of $D$.} Choose an isomorphism $N^*\xrightarrow{\sim}N$. The composite $L\to L/bJ\simeq N^*\to N$ lifts through $I\to I/bR=N$, because $\Ext^1_R(L,R)=0$. Write this lift as multiplication by $j\in D=\Hom_R(L,I)$. Then
\begin{equation}\label{eq:I-and-D}
I=jL+bR,\qquad D=jR+bI=jR+b^2R .
\end{equation}
For the second equality, note that every $f\in D$ induces a map $L/bJ\to N$, since $fJ\subseteq R$. As $\End_B(N)=B$, this map is a scalar multiple over $B$ of the map induced by $j$. After subtracting an $R$-multiple of $j$, the map $L\to I$ lands in $bR$, so it belongs to $bI$. Finally, $bjL\subseteq jR$ since $bL\subseteq R$.

\emph{The pencil.} Suppose that $J$ is not free. Then $D$ is not free, and $j,b^2$ form a minimal generating pair, by~\eqref{eq:I-and-D}. Apply Section~\ref{sec:scroll} with
\[
M=D,\qquad M^*=J,\qquad(M^*)^\dagger=I ;
\]
this is legitimate, since $J=I^\dagger$ is CM, and the rank and image conditions of that section do not depend on the choice of basis of $\ol D$. For $s=\tilde\lambda j+\tilde\nu b^2$ we have
\[
\sigma_s=\lambda\sigma_j\colon\ol L\longrightarrow\ol I,
\]
since $b^2L\subseteq\m I$. By Lemma~\ref{lem:rank-test} a regular member exists, and its cokernel on tops has dimension one, by Lemma~\ref{lem:koszul}. As $\mu_R(I)=3$, the image of $\sigma_j$ is a plane and $b^2$ is singular. A nonzero functional annihilating this plane satisfies the hypothesis of Corollary~\ref{cor:constant}. Consequently
\[
A_j+tA_{b^2}\colon\ol J\xrightarrow{\ \sim\ }V_0\subseteq V=\m/\m^2\qquad(t\in k)
\]
are isomorphisms onto the same subspace $V_0$ of codimension two.

\emph{A determinant without roots.} Let $S$ be the image of the ordinary product $L^2$ in $\ol J$, and put $H=A_jS$. Then $A_{b^2}S=0$, since $b^2L^2\subseteq\m^2$. Choose $a_1,a_2\in L$ lifting generators of $N^*=L/bJ$. By~\eqref{eq:I-and-D} and Proposition~\ref{prop:surface},
\[
\m=LI=jL^2+bL,\qquad L=Ra_1+Ra_2+bJ .
\]
Writing brackets for linear parts, this gives
\[
V=H+\im A_{b^2}+k[ba_1]+k[ba_2].
\]
The first two summands lie in $V_0$, which has codimension two, so they must span it. Thus $A_{b^2}$ induces a surjection $\ol J/S\to V_0/H$. These spaces have the same dimension, since $A_j$ induces an isomorphism between them. Each $A_j+tA_{b^2}$ also induces an isomorphism, as its restriction to $S$ agrees with that of $A_j$. If the spaces had positive dimension, the determinant of the induced pencil would be a nonconstant polynomial in $t$, with leading coefficient the nonzero determinant of the map induced by $A_{b^2}$; yet it has no root in $k$. Hence $S=\ol J$, and Nakayama's lemma gives $J=L^2$. Now $bJ\subseteq\m L$, so $\mu_R(L)=\mu_B(N^*)=2$, a contradiction.
\end{proof}

\subsection{The double cover}

\begin{proof}[Proof of Theorem~\ref{thm:main}, \textup{(1)}$\Rightarrow$\textup{(2)}]
If $r(R)=2$, Proposition~\ref{prop:scroll} shows that $R$ belongs to (S). Suppose $r(R)\ge 3$. By Propositions~\ref{prop:dim-three}, \ref{prop:surface} and~\ref{prop:square},
\[
d=3,\qquad LI=\m,\qquad\mu_R(I)=3,\qquad L^{[2]}\simeq R .
\]
An isomorphism $L^{[2]}\to R$ is multiplication by a scalar $\theta$ in the fraction field $K$, and $\theta L=I$, by localization on $U$ and reflexivity.

\emph{The cover.} Inside $K[t]/(t^2-\theta)$ consider the finite $R$-algebra $S=R\oplus Lt$. It is complete and local, since the odd part of $S/\m S$ has square zero and $R$ is complete. Using $\theta L^2=IL=\m$, its maximal ideal $\q$ satisfies
\[
\q=\m\oplus Lt,\qquad\q^2=\m\oplus\m Lt,\qquad\edim S=\mu_R(L)=3=\dim S .
\]
Hence $S$ is regular, and three minimal generators of $Lt$ form a regular system of parameters; call them $x,y,z$. Give $S$ the $\ZZ/2$-grading with even part $R$ and odd part $Lt$.

\emph{Identifying $S$.} In the equicharacteristic case, choose a coefficient field inside $R$. The map $k[[X,Y,Z]]\to S$ sending the variables to the three parameters is an isomorphism and preserves parity. In mixed characteristic, choose the coefficient ring $W(k)$ inside $R$. The surjection $W(k)[[X,Y,Z]]\to S$ preserves parity. Since $p=\charac k$ lies in $\q^2$, we may write $p=F(x,y,z)$ with $F$ of order at least two in the variables, and we keep only its even terms, by projecting onto $R$. The projections are continuous, since $S$ is finite over $R$ and $\sqrt{\m S}=\q$. After dividing by $p-F$, the source is regular local of dimension three, so the surjection becomes an isomorphism. Taking the degree-zero part gives (V) in both cases. This argument uses no sign involution, so it also works in characteristic two.
\end{proof}

% ==================================================================
\section{Auslander--Reiten theory and bounded components}\label{sec:AR}
% ==================================================================

We now drop Setting~\ref{setting}. The aim of this section is to detect finite CM type by looking at just one component of the Auslander--Reiten quiver: if the ranks in the component of $R$ are bounded, the category is finite (Lemma~\ref{lem:bounded}). This is used for the converse of Theorem~\ref{thm:main} and for the tests in Sections~\ref{sec:surface-test} and~\ref{sec:hypersurface-test}.

In this section $R$ is a complete Cohen--Macaulay local ring with algebraically closed residue field, $d\ge 2$, and $R$ is regular on the punctured spectrum. Thus $R$ is a normal domain, and CM modules are reflexive and locally free on the punctured spectrum. We do \emph{not} assume finite CM type. Put $L=\omega_R$.

\subsection{The ordinary quiver}

For indecomposable $X,Y\in\CM R$ write
\[
a(Y,X)=\dim_k\rad(Y,X)/\rad^2(Y,X).
\]
Here the radical consists of the non-isomorphisms between indecomposables, and its square consists of sums of composites of two radical maps through indecomposables; the quotient is killed by $\m$. We use the quiver whose vertices are the isomorphism classes of indecomposables, including $R$, with $a(Y,X)$ arrows from $Y$ to $X$. Connectivity and distance always refer to these arrows with their directions forgotten. The translation is not an extra edge.

We recall the parts of Auslander--Reiten theory that we need \cite[Propositions~10.16, 10.25, 10.27, Theorem~10.17 and Corollaries~10.18, 10.26]{LW}. For $X\not\simeq R$ there is an \emph{Auslander--Reiten} (AR) sequence
\[
0\longrightarrow\tau X\longrightarrow E(X)\longrightarrow X\longrightarrow 0 .
\]
The right-hand map is minimal right almost split: it is not a split epimorphism, every map from a CM module to $X$ that is not a split epimorphism factors through it, and every endomorphism of its source that commutes with it is invertible. The left-hand map satisfies the dual conditions. The translation $\tau$ is a bijection from the nonfree indecomposables to the indecomposables other than $L$. Indeed, dualizing the AR sequence ending in $Y^\dagger$ gives the AR sequence starting at $Y$, whenever $Y\not\simeq L$ is indecomposable, and uniqueness gives the inverse bijection. One computes $\tau X$ by taking the $d$-th syzygy of the transpose of $X$, removing free summands, and applying $(-)^\dagger$; the transpose is the cokernel of the dual of a minimal free presentation. A nonzero element of the socle of $\Ext^1_R(X,\tau X)$, as an $\End_R(X)$-module, gives the AR sequence.

For $X=R$, take a minimal CM approximation $0\to K\to E(R)\to\m\to 0$, where $K$ has finite injective dimension. The composite $E(R)\to\m\to R$ is minimal right almost split, and its canonical dual is the minimal left almost split map at $L$. In the Gorenstein case $K$ has finite projective dimension.

For clarity we describe how to construct this approximation \cite[Proposition~9.15 and Theorem~9.18]{LW}. For a module $Y$, start with a free cover $F\to Y$ and write $Y_1=\Omega_RY$. Suppose that an approximation $0\to K'\to M'\xrightarrow{g}Y_1\to 0$ is known. Embed $M'$ by a map $i\colon M'\to L^{\oplus a}$ with CM cokernel, by dualizing a free cover of $M'^\dagger$. With $j\colon Y_1\to F$ the inclusion, put
\[
E'=(F\oplus L^{\oplus a})\big/\{(jg(m),-i(m)) : m\in M'\}.
\]
Then the sequence $0\to F\to E'\to\coker i\to 0$ shows that $E'$ is CM. The surjection $E'\to Y$ has kernel $L^{\oplus a}/i(K')$, which has finite injective dimension, so this is an approximation of $Y$. The construction starts with the identity on a CM syzygy, which is reached in at most $d$ steps by the depth lemma. Apply it to $Y=\m$, and remove direct summands of the middle term that lie in the kernel until the map is right minimal.

\subsection{Arrows and direct summands}

The multiplicity of $Y$ in $E(X)$ is $a(Y,X)$, also for $X=R$. Indeed, a minimal right almost split map induces a surjection from the top of the representable functor of its source onto the radical modulo its square. Write its components as $f_i$. Every radical map from $Y$ factors through the row $(f_i)_i$, and modulo the square of the radical only the components with source $Y$ contribute, with coefficients in $\End_R(Y)/\rad\End_R(Y)=k$. Suppose there were a linear relation, and lift its coefficients to $R$. Every product in the square of the radical factors through the row with radical coefficients, by the almost split property. Subtracting these factorizations gives a relation with a unit coefficient, which contradicts minimality. The analogous statement holds dually on the left. Hence
\begin{equation}\label{eq:mesh}
a(Y,X)=a(\tau X,Y)\qquad(X\not\simeq R).
\end{equation}
In particular the quiver is locally finite. The incoming neighbours of $X$ are obtained by decomposing $E(X)$, and the outgoing neighbours by dualizing the same calculation at $X^\dagger$. Thus the neighbours can be found from $X$ without first knowing any other vertices.

Whether a given module $Y$ is decomposable can be tested on its endomorphism ring. Let $A=\End_R(Y)$. Then $A$ is finite over $R$ and $\m A\subseteq\rad A$. Idempotents lift modulo $\m A$ by completeness: starting from any lift $e$, the iteration $e\mapsto 3e^2-2e^3$ squares the ideal containing the error $e^2-e$ at every step and preserves the residue class, so it converges to an idempotent. Consequently $Y$ is indecomposable exactly when $Y\neq 0$ and the finite-dimensional $k$-algebra $A/\m A$ has no idempotents other than $0$ and $1$.

\subsection{A bounded component}

\begin{lemma}\label{lem:bounded}
If the ranks in the component containing $R$ are bounded, then the whole quiver is finite and connected. In particular, if $R$ has finite CM type, its quiver is connected.
\end{lemma}

\begin{proof}
\emph{Step 1: a uniform annihilator.} We first show that a single system of parameters $x_1,\dots,x_d$ annihilates $\Ext^1_R(M,N)$ for every $M\in\CM R$ and every $N\in\modcat R$. Every MCM module is a $d$-th syzygy, allowing non-minimal resolutions. Indeed, for $Y$ of positive depth that is locally free away from $\m$, generators of $Y^*$ define a map $Y\to R^s$ that is split injective away from $\m$. Its kernel has finite length, so it is zero. Its cokernel is locally free away from $\m$ and has depth at least $\depth Y-1$. Iterate $d$ times, starting with $M$. Since $R$ is excellent, \cite[Proposition~3.6]{DKLO} applies with $\mathcal X=\CM R$, $\mathcal Y=\modcat R$ and $(n,m,\ell)=(d,d,0)$; here $\mathcal X$ contains the $d$-th syzygies of modules of finite length, by the depth lemma. Thus the vanishing locus of the common annihilator of all positive Ext groups between these two categories is the singular locus. So the annihilator contains a power of $\m$, which proves the claim.

\emph{Step 2: reduction preserves indecomposability.} Put $I_0=(x_1,\dots,x_d)$ and $J=(x_1^2,\dots,x_d^2)$. A map $M/JM\to N/JN$ between reductions of MCM modules lifts to a map $M\to N$ that agrees with it modulo $I_0$ \cite[Proposition~14.9]{LW}. Indeed, put $N_i=N/(x_1^2,\dots,x_i^2)N$. For a map $M\to N_i$, the obstruction to lifting its reduction modulo $x_i$ to $N_{i-1}$ is $x_i$ times the original obstruction in $\Ext^1_R(M,N_{i-1})$, by naturality for the sequences with $x_i^2$ and $x_i$. It is therefore zero. Proceed successively from $i=d$ down to $1$.

It follows that reduction modulo $J$ preserves indecomposability \cite[Corollary~14.12]{LW}. Indeed, if $M$ is indecomposable, an idempotent on $M/JM$ induces one in the image of the local ring $\End_R(M)$ on $M/I_0M$, where it is zero or one. Since $I_0^{d+1}\subseteq J$, the idempotent or its complement is nilpotent, hence zero. A non-isomorphism between indecomposables also stays a non-isomorphism: otherwise lift the inverse as above; the two composites induce identities modulo $I_0$ and are invertible by Nakayama's lemma.

\emph{Step 3: a length bound.} Suppose that the ranks in the component are bounded by $r$. The reduced modules then have length at most $b=r\,\ell_R(R/J)$, by the multiplicity formula for a parameter ideal. By the Harada--Sai lemma \cite[Lemma~14.4]{LW}, every composite of $2^b$ radical maps between such indecomposables is zero modulo $J$.

\emph{Step 4: reaching every vertex.} For any indecomposable $N$, choose a map $R\to N$ that is nonzero on tops. Unless $N\simeq R$, this map factors through the minimal left almost split map at $R$, and some summand of that factorization is nonzero on tops. Keep this summand. As long as its last map to $N$ is not an isomorphism, factor that map in the same way, always keeping the entire composite nonzero on tops. Each step adds an arrow in the component of $R$, and the length bound forces us to reach $N$ in at most $2^b$ steps. A ball of finite radius in a locally finite graph is finite, which proves the assertion.
\end{proof}

\subsection{The separated graph}\label{subsec:separated}

We record a graph construction shared by both finite tests. The \emph{separated graph} has two vertices $X^+$ and $X^-$ for each $X$, and $a(Y,X)$ undirected edges between $X^+$ and $Y^-$. Suppose that a permutation $\sigma$ of the chosen vertices satisfies $a(Y,X)=a(\sigma X,Y)$ throughout. Then the rule
\[
\Theta(X^+)=(\sigma X)^-,\qquad\Theta(Y^-)=Y^+
\]
defines an automorphism of the separated graph. It interchanges the signs, and $\Theta^2$ acts by $\sigma$.

Suppose moreover that $\sigma$ preserves a weight assigned to both copies of each vertex. Then the ordinary component of a vertex carries exactly the same set of weights as the separated component of either copy. Indeed, a separated walk projects to an ordinary walk. Conversely, given an ordinary walk, at each step apply a power of $\Theta$ to the edge representing the next arrow, so that its starting endpoint is the current copy or its translate. This produces a walk with the desired weights, whose vertices may project to translates of the original vertices.

% ==================================================================
\section{The two threefolds}\label{sec:two-threefolds}
% ==================================================================

We now prove the converse in Theorem~\ref{thm:main}, by determining all indecomposable MCM modules for both families. With $L=\omega_R$, each isomorphism class is listed once.

\begin{proposition}\label{prop:lists}
The indecomposable MCM modules for the two families are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lcl@{}}
\toprule
family & $r(R)$ & indecomposable MCM modules\\
\midrule
(S) & 2 & $R,\ L,\ \Omega L,\ (\Omega L)^\dagger,\ \Omega^2L$\\
(V) & 3 & $R,\ L,\ \Omega L$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

In characteristic zero these lists are classical \cite[Propositions~16.10 and 16.12]{Y}, \cite[Examples~3.2 and 3.3]{L}. We give proofs that are also valid in mixed characteristic and in residue characteristic two.

\subsection{The scroll}

\begin{proof}[Proof for \textup{(S)}]
Let $Q$ be a complete regular local ring with regular parameters $x,y,z,u,v$ and maximal ideal $\n$, and put
\[
R=Q/(xz-y^2,\ xv-yu,\ yv-zu).
\]
By Lemma~\ref{lem:scroll-domain}, $R$ is a three-dimensional Cohen--Macaulay domain of type two.

\emph{Regularity on the punctured spectrum.} Consider the closed subscheme of $\PP^1_Q$, with homogeneous coordinates $[s:t]$, defined by
\[
sy=tx,\qquad sz=ty,\qquad sv=tu .
\]
Its projection factors through $\Spec R$ and is an isomorphism over $U$, where a unit entry of the matrix determines the ratio $[s:t]$. By properness every closed point lies over $\n$. On the chart $s=1$, at a closed point with residue coordinate $\lambda$, the equations have independent linear parts $y-\lambda x$, $z-\lambda y$, $v-\lambda u$ in the regular local ring of the chart. The same holds on the chart $t=1$, by interchanging the rows. Thus the incidence scheme is regular at every closed point, and hence everywhere. Serre's criterion now shows that $R$ is a normal domain.

\emph{Some fractional ideals.} In the fraction field of $R$ set
\[
t=y/x=v/u,\qquad L=(1,t),\qquad I=(x,y,u),\qquad J=(1,t,t^2).
\]
The Hilbert--Burch resolution presents $\omega_R$ by the matrix with rows $(x,y,u)$ and $(y,z,v)$. Sending the two generators to $-t$ and $1$ gives a surjection onto $L$, hence an isomorphism, by rank and torsion-freeness. In particular $R$ has type two. The ideals $I$ and $xJ=(x,y,z)$ are CM, since their quotients are regular of dimension two. We claim that
\[
L^*=I,\qquad J^*=(x,u^2),\qquad I^\dagger=J .
\]
In $R_1=R/xR=Q/(x,y^2,yu,yv-zu)$, the annihilator of $y$ is $(y,u)$. Indeed, in an equality $yc=y^2a+yub+(yv-zu)d$ over $Q/(x)$, the prime element $y$ divides $d$, so we can cancel $y$. This proves the first formula. Since $t^2=z/x$, a multiplier in $J^*$ reduces in $R_1$ to an element annihilating both $y$ and $z$. Write it as $au+by$. Then $0=z(au+by)=y(va+zb)$, so $va+zb=0$ in $Q/(x,y,u)$. There $v,z$ form a regular sequence, whence $(a,b)\equiv d(z,-v)$ modulo $(y,u)$ for some $d$. It follows that $au+by\in(u^2)$ in $R_1$, and conversely $u^2$ kills both $y$ and $z$. This proves the second formula. The third follows from $I=L^*$ and $J=L^2$ on $U$, and reflexivity.

\emph{An AR sequence.} Let $Z=\Omega_RI\subset R^3$, for the generators of $I$ given above. There is a non-split exact sequence
\begin{equation}\label{eq:scroll-AR}
0\longrightarrow R\xrightarrow{\ (1,\,-t,\,u)^t\ }L^{\oplus 2}\oplus I\xrightarrow{\ \psi\ }Z\longrightarrow 0,
\end{equation}
where
\[
\psi(c,d,e)=c\,(0,-u,y)^t+d\,(-u,0,x)^t+e\,(-t,1,0)^t .
\]
Indeed, an element of the kernel satisfies $e=uc$ and $d=-tc$, so $c\in\End_R(L)=R$. The values of $\psi$ at $(1,0,0)$, $(0,1,0)$ and $(0,0,x)$ are the three Koszul relations of $x,y,u$, up to sign. Its values at $(t,0,0)$, $(0,t,0)$ and $(0,0,y)$ are
\[
(0,-v,z)^t,\qquad(-v,0,y)^t,\qquad(-z,y,0)^t .
\]
Their scalar products with $(x,y,u)$ over $Q$ give the three minors, up to sign. Hence any relation lifted to $Q$ can be corrected by these last three columns to a relation over $Q$. Since $x,y,u$ form a regular sequence there, the corrected relation is Koszul. This proves surjectivity. The sequence does not split, since the middle term has no free summand.

\emph{Translates.} For a nonfree indecomposable $X\in\CM R$, the AR translate is $(\Omega_R(X^*))^\dagger$, after removing free summands from the syzygy \cite[Proposition~10.16 and Theorem~10.17]{LW}. Here $Z$ has no free summand. Indeed, dualizing $0\to Z\to R^3\to I\to 0$, the image of $(R^3)^*\to Z^*$ has depth at least two, because its kernel is $I^*=L$. This image agrees with $Z^*$ on $U$, hence everywhere. Every map $Z\to R$ therefore extends to $R^3$, and so has image in $\m$, by minimality. Thus $Z^\dagger=\tau L$ is indecomposable. Both $I$ and $J$ are nonfree, since $I$ and $xJ$ each have three generators with independent linear parts. Thus $I^*=L$ and $J^*=(x,u^2)$ are minimally generated by two elements, by reflexivity. For any two-generated fractional ideal $(a,b)$, the kernel of the row $(a,b)$ is its dual, via $c\mapsto(-bc,ac)^t$. Hence $\tau I=I^\dagger=J$ and $\tau J=J^\dagger=I$. Since $LI=\m$, the stable endomorphism ring of $L$ is $k$. AR duality gives $\Ext^1_R(L,Z^\dagger)\simeq k$, so the canonical dual of~\eqref{eq:scroll-AR} is the AR sequence ending in $L$, and~\eqref{eq:scroll-AR} is itself an AR sequence.

\emph{Closing up the component.} The arrows $I\to Z$ and $Z^\dagger\to J$ show that both $Z$ and $Z^\dagger$ occur in the middle term of the AR sequence from $I$ to $J$ \cite[Proposition~10.25]{LW}. This middle term has rank two, so it is $Z\simeq Z^\dagger$. Likewise, the arrows $J\to L$ and $R\to I$ show that the AR sequence from $J$ to $I$ has middle term $R\oplus L$. Thus the set $\{R,L,I,J,Z\}$ is closed under AR sequences. It is also closed under irreducible maps. For an incoming arrow, the only remaining case is $X\to R$ with $X\not\simeq L$. The AR sequence starting at $X$ gives an arrow $R\to\tau^{-1}X$. The sequence starting at $R$ now puts $\tau^{-1}X$ in the list, and hence also $X$. Outgoing arrows follow by canonical duality. Thus the component of $R$ is contained in the list, and Lemma~\ref{lem:bounded} proves that the list is complete.

\emph{Naming the modules.} The two-generator presentation of $L$ gives $I\simeq\Omega L$, so $J=I^\dagger=(\Omega L)^\dagger$ and $Z\simeq\Omega^2L$. To tell $I$ and $J$ apart, observe that
\[
\tr_RI=\m,\qquad\tr_RJ=(x,y,z,u^2,uv,v^2)\neq\m .
\]
The remaining modules are distinguished by their ranks and numbers of generators.
\end{proof}

\subsection{The even subring}

\begin{proof}[Proof for \textup{(V)}]
\emph{The ring.} Let $S$ be the regular cover in the definition of (V), with odd parameters $x,y,z$ and maximal ideal $\q$, and write $S=R\oplus S_1$ for its decomposition by parity. The ring $R$ is complete and local, and it is topologically generated over the coefficient ring by the six quadratic monomials. These monomials generate its maximal ideal $\m$, since in the Witt vector presentation $p=F$ has only terms of even degree at least two. Also $S_1=Rx+Ry+Rz$, so $S$ is finite over $R$. The sequence $x^2,y^2,z^2$ is regular on $S$, hence on $R$. Modulo these squares, the maximal ideal of $R$ has square zero, with basis $xy,xz,yz$ over $k$; independence follows in degree two of the associated graded ring of the regular local ring $S$. Thus $R$ is Cohen--Macaulay of dimension three and type three. Away from $\m$, one of the squares is invertible; there the corresponding odd parameter generates $S_1$ freely, so regularity descends from $S$ by faithful flatness.

\emph{Lifting modules to $S$.} For $X\in\CM R$ take $P=(S\otimes_RX)^{**}$, with the double dual taken over $S$ and with $X$ placed in even degree. Then $X\to P_0$ is an isomorphism away from $\m$, by local freeness, and hence everywhere, since both have depth at least two. Indeed, $\sqrt{\m S}=\q=(x,y,z)S$, so $\depth_RP=\depth_SP\ge 2$. Computing local cohomology on the three squares gives
\[
H^2_\q(P)_0=H^2_\m(X)=0 .
\]
Multiplication by any odd parameter kills $H^2_\q(P)$, since only the odd part can be nonzero. Local duality now gives $\q\Ext^1_S(P,S)=0$.

\emph{The structure of $P$.} By the Auslander--Buchsbaum formula there is a minimal graded free resolution $0\to F_1\to F_0\to P\to 0$; homogeneous bases are obtained by lifting bases modulo $\q$. The image of $F_0^*\to F_1^*$ equals $\q F_1^*$, by minimality and the annihilation just proved. For each homogeneous basis element of $F_1^*$, lift its multiples by $x,y,z$ to homogeneous vectors of $F_0^*$. Their classes are independent modulo $\q$, since their images form a basis modulo $\q^2F_1^*$. Complete them to a homogeneous basis, and subtract combinations of the chosen lifts so that the extra vectors map to zero. For $a\in\ZZ/2$, write $S\langle a\rangle$ for a graded free module on one generator of degree $a$, and set
\[
C(a)=\coker\Bigl(S\langle a\rangle\xrightarrow{\ (x,y,z)^t\ }S\langle a+1\rangle^{\oplus 3}\Bigr).
\]
Dualizing back shows that $P$ is a graded direct sum of modules $S\langle a\rangle$ and $C(a)$. In particular
\[
X\in\add\bigl(R\oplus S_1\oplus C(0)_0\oplus C(1)_0\bigr),
\]
which already gives finiteness, by the Krull--Schmidt theorem.

\emph{$C(1)$ does not occur.} The defining sequence identifies $H^2_\q(C(a))$ with the common kernel of $x,y,z$ on $H^3_\q(S\langle a\rangle)$, that is, with its socle. This socle is one-dimensional, by local duality, and it is generated by the class of $1/(xyz)$ times the chosen generator in the \v{C}ech complex. Indeed, this class is killed by $x,y,z$, and it is nonzero, since $(xyz)^j\notin(x^{j+1},y^{j+1},z^{j+1})$ for all $j\ge 0$, by regularity of the parameters. It has degree $a+1$ modulo two. For $a=1$ its even part would contradict $H^2_\q(P)_0=0$. Thus every $X$ belongs to $\add(R\oplus S_1\oplus C(0)_0)$.

\emph{The indecomposables.} The odd part of the Koszul resolution of $k$ over $S$ gives an exact sequence
\[
0\to R\to S_1^{\oplus 3}\to R^3\to S_1\to 0,
\]
where the first map is the column of parameters in suitable Koszul bases. Hence $C(0)_0\simeq\Omega_RS_1$. Multiplication induces an isomorphism $(S\otimes_RC(0)_0)^{**}\simeq C(0)$ over $S$: this holds away from $\q$, because an odd parameter is a unit there, and it extends by reflexivity, since $C(0)$ is free away from $\q$ and has depth two. The module $C(0)$ is indecomposable over $S$: a decomposition would give two reflexive summands of rank one, both free over the factorial ring $S$, whereas $\mu_S(C(0))=3$. The functor $X\mapsto(S\otimes_RX)^{**}$ preserves direct sums and detects nonzero MCM modules, since it recovers the even part. Thus $C(0)_0$ is indecomposable of rank two. Finally, $S_1$ has rank one and three generators, so it is the only nonfree indecomposable of rank one, and it must be $L$, since $R$ has type three.
\end{proof}

This proves Proposition~\ref{prop:lists}, and with it the implication (2)$\Rightarrow$(1) of Theorem~\ref{thm:main}, which is now proved in full.

% ==================================================================
\section{Six modules for a normal surface}\label{sec:surface-test}
% ==================================================================

In this section we give a finite test for finite CM type of a normal surface. Starting from the free module, we walk along the Auslander--Reiten quiver for at most six steps. Either a decomposable module appears, and then the ring has finite CM type, or the walk continues forever and produces an indecomposable module of every rank.

Let $R$ be a complete normal local domain of dimension two with algebraically closed residue field. Normality makes $R$ Cohen--Macaulay and regular on the punctured spectrum, as required in Section~\ref{sec:AR}. Put
\[
\sigma X=(L\otimes_RX)^{**}\qquad(X\in\CM R).
\]
Since the CM modules here are exactly the reflexive modules, $\sigma$ is an additive equivalence, with inverse $(L^*\otimes_R-)^{**}$; the identities for the inverse may be checked away from the closed point and then extended by reflexivity. It preserves ranks, and $\sigma R=L$. For a nonfree indecomposable $X$ we have $\sigma X\simeq\tau X$. Indeed, $\Omega^2\Tr X$ is stably $X^*$, by the dual presentation; $X^*$ has no free summand; and $(X^*)^\dagger\simeq(L\otimes_RX)^{**}$ by reflexivity.

\begin{theorem}\label{thm:surface}
Start with $X_0=R$ and $X_1=E(R)$, the middle term of the fundamental sequence
\[
0\longrightarrow L\longrightarrow E(R)\longrightarrow R\longrightarrow k\longrightarrow 0 .
\]
When $X_i$ is indecomposable and $1\le i\le 5$, define $X_{i+1}$ by cancellation in the AR middle term:
\begin{equation}\label{eq:recursion}
E(X_i)\simeq\sigma X_{i-1}\oplus X_{i+1}.
\end{equation}
Stop at the first decomposable $X_i$, or upon reaching $X_6$. Then $\rank X_i=i+1$, and $R$ has finite CM type if and only if one of the modules constructed is decomposable. If all six modules are indecomposable, the recursion continues indefinitely and produces an indecomposable module of every positive rank.

The first decomposable module and its indecomposable summands have ranks given by one of the following rows.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}cl@{}}
\toprule
$\rank X_i$ & ranks of the summands, with multiplicity\\
\midrule
2 & $1+1$\\
3 & $1+1+1$ or $1+2$\\
4 & $2+2$\\
5 & $2+3$\\
7 & $3+4$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
\emph{The vertex $R$.} We have $\Ext^1_R(\m,L)\simeq\Ext^2_R(k,L)\simeq k$; take the corresponding non-split extension of $\m$ by $L$. Its middle term is CM: the connecting homomorphism $\Hom_R(L,L)\to\Ext^1_R(\m,L)$ sends the identity to the chosen nonzero class, and is thus onto, and the higher Ext groups of $\m$ into $L$ vanish. This gives a CM approximation, since $L$ has finite injective dimension. If the middle term had a nonzero direct summand contained in the kernel, it would split off from the indecomposable kernel $L$ and thus be the whole kernel, which would split the extension. Hence the approximation is minimal. This is the fundamental sequence \cite[pp.~267--268]{LW}. Its middle term has rank two and reflexive determinant $L$, by restriction to the punctured spectrum. The alternating product gives $E(R)\simeq E(R)^\dagger$ there, and hence everywhere. Duality now gives $a(Y,R)=a(L,Y)$ for all $Y$, since the minimal left almost split map at $L$ has target $E(R)^\dagger$. Thus~\eqref{eq:mesh} holds with $\sigma$ at every vertex.

\emph{The rank equation.} In the separated graph of Section~\ref{subsec:separated}, give $X^+$ and $X^-$ the weight $\rank X$. On the plus side, the fundamental and AR sequences give
\begin{equation}\label{eq:rank-equation}
2r(v)=\sum_{w\sim v}r(w),
\end{equation}
and the same holds on the minus side, by applying $\Theta$. Neighbours are always counted with edge multiplicities. At $R^+$, begin by listing all neighbours. If there is only one, continue along that edge. At each subsequent vertex, delete the edge just traversed from its list of incident edges; continue if one edge remains, and stop if two or more remain.

This is exactly the recursion in the theorem. To see the labels, note that whenever the current vertex has been placed at $X_i^+$, the next vertex, if it is unique, has label $X_{i+1}^-$. Applying $\Theta$ moves it to $X_{i+1}^+$ and turns the preceding vertex into $(\sigma X_i)^-$. So deleting the preceding edge removes one copy of $\sigma X_i$ from the next middle term, and the Krull--Schmidt theorem makes this cancellation unambiguous. Equation~\eqref{eq:rank-equation} gives the successive weights $1,2,3,\dots$ until the first split, with the remaining weights at a vertex of weight $m$ summing to $m+1$. In particular the remaining list cannot be empty.

\emph{The first split.} The split at a vertex of weight $m$ refers to the decomposition of the \emph{next} module, which has rank $m+1$. If the split occurs at weight one, both neighbours have weight one, and along either continuation all weights are one, by~\eqref{eq:rank-equation}. At weight two the remaining sum is three, which can split as $1+1+1$ or $1+2$. Each new neighbour of weight one is terminal, and from a new vertex of weight two the remaining sum is two, so all further weights are at most two.

Suppose that $m\ge 3$ is the first split weight. Each new neighbour has weight at least $\lceil m/2\rceil$, by~\eqref{eq:rank-equation}, so there are exactly two of them. If $m$ is odd, they both have weight $(m+1)/2$, and each has remaining sum one. A vertex adjacent to one of weight one has weight at most two. Hence $m=3$, and both arms end in a vertex of weight one. If $m$ is even, the two weights are $m/2$ and $m/2+1$. The first is terminal and the second has remaining sum two. It must have a neighbour of weight at most two, so $m/2+1\le 4$. For $m=4$ the longer arm has weights $3,2,1$, and for $m=6$ it has weights $4,2$. These statements follow by subtracting the preceding weight at each step, and the argument counts edges even if vertices coincide. This proves the table, and shows that the weights in the entire component are bounded by six whenever a split occurs.

\emph{Conclusion.} A split bounds the ranks in the ordinary component of $R$, by the walk argument of Section~\ref{subsec:separated}. Lemma~\ref{lem:bounded} therefore gives finite CM type. Conversely, if the path reaches weight seven without splitting earlier, there can never be a first split, and the strictly increasing weights prove that the CM type is infinite.
\end{proof}

\begin{corollary}\label{cor:rank-seven}
For a complete normal surface with algebraically closed residue field, the following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $R$ has finite CM type.
\item Every indecomposable MCM module has rank at most six.
\item There is no indecomposable MCM module of rank seven.
\end{enumerate}
\end{corollary}

\begin{proof}
A split bounds the ranks by six in the component of $R$, which is the entire quiver by Lemma~\ref{lem:bounded}. Without a split, the recursion produces every positive rank.
\end{proof}

\begin{remark}\label{rem:A1-example}
For a regular surface the Koszul sequence gives $X_1=R^2$, so the test stops at once. For a less trivial example, let $R=k[[x,y,z]]/(xz-y^2)$ and $I=(x,y)$. The map
\[
I\oplus I\longrightarrow\m,\qquad(a,b)\longmapsto a+(y/x)b,
\]
has kernel $R(-y,x)$. Indeed, $b$ and $(y/x)b$ must both lie in $I$. Writing $b=cx+dy$ shows that $dz\in I$, hence $d\in I$, since $R/I=k[[z]]$. Then $b\in xR$, since $yI\subseteq xR$. Here $I$ is CM by the depth lemma, since $R/I=k[[z]]$. The map onto $\m$ is surjective, since its image contains $x,y,z$. The middle term is CM, whereas $\depth\m=1$, so this is the non-split extension. As $L\simeq R$, the test stops at rank two. This computation works unchanged in characteristic two.
\end{remark}

\begin{remark}\label{rem:actual-AR}
One must use actual AR sequences in~\eqref{eq:recursion}. Tensoring the fundamental sequence reflexively with a nonfree indecomposable $X_i$ gives a split sequence if the residue characteristic divides $\rank X_i$ \cite[Theorem~10.32]{LW}. No tensor formula for the middle term was used above.
\end{remark}

% ==================================================================
\section{Cyclic covers and multiplicity}\label{sec:covers}
% ==================================================================

The surface test needs no assumption on a quotient presentation of $R$. In this section we nevertheless restrict the equations of the canonical cover: a hypersurface with finitely many graded indecomposables has multiplicity two (Lemma~\ref{lem:multiplicity}). When the order of the canonical class is divisible by the residue characteristic, the distinction between graded and ordinary CM type matters, and we keep track of it.

\subsection{A multiplicity bound}

Let $G=\ZZ/n$, and let $(A,\q,k)$ be a complete local ring with a $G$-grading for which $\q$ is homogeneous. Assume that the residue field $k$ is algebraically closed and concentrated in degree zero. A \emph{graded MCM module} is a $G$-graded module whose underlying module is MCM, and maps are required to preserve degrees. We count isomorphism classes in this category, including all shifts. For an ungraded module $N$ put
\[
\mathcal P(N)=\bigoplus_{i\in G}Ne_i,\qquad a_j\cdot(ve_i)=(a_jv)e_{i+j}\quad(a_j\in A_j).
\]
Here $ve_i$ has degree $i$, and maps act componentwise. This exact functor takes $A$ to a graded free module with basis $b_i=1e_{-i}$ for $i\in G$; indeed $a_jb_i=a_je_{j-i}$. For multiplication by $a_j$, the induced map satisfies
\[
\mathcal P(\cdot a_j)(b_i)=a_jb_{i+j}.
\]
It follows that $\mathcal P$ takes minimal free resolutions to minimal graded free resolutions, which stay minimal after the grading is forgotten, since every homogeneous component of an element of $\q$ lies in $\q$.

\begin{lemma}\label{lem:multiplicity}
Suppose that $A$ is a singular hypersurface of dimension $d\ge 2$ with only finitely many indecomposable graded MCM modules up to isomorphism. Then $e(A)=2$. In particular, by taking $n=1$, the same holds for ordinary finite CM type.
\end{lemma}

\begin{proof}
We use a Koszul matrix factorization, following the method of \cite[proof of Theorem~8.2, (8.2.1)]{LW}. Write $A=Q/(f)$ with $(Q,\mathfrak r)$ a complete regular local ring of dimension $d+1$ and $0\neq f\in\mathfrak r^2$. Choose regular parameters lifting homogeneous minimal generators of $\q$, of degrees $d_1,\dots,d_{d+1}$, and write $X_i$ for their initial forms, so that $\gr_{\mathfrak r}Q=k[X_1,\dots,X_{d+1}]$. We need a grading only on $A$.

\emph{A family of modules.} Suppose that $f\in\mathfrak r^3$. Its class in $\mathfrak r^3/\mathfrak r^4$ is a cubic form, possibly zero, and its zero locus in $\PP^d(k)$ is infinite, since $d\ge 2$. For any point $b$ of this locus, take parameters $u_1,\dots,u_d,w$ lifting linear coordinates in which $b=[0:\dots:0:1]$. The cubic has no pure $w^3$ term, so
\[
f=\sum_{i=1}^du_ia_i+w^2(w^2e),\qquad a_i\in\mathfrak r^2,\ e\in Q ;
\]
indeed $\mathfrak r^4\subseteq(u_1,\dots,u_d)\mathfrak r^2+(w^4)$. On the exterior algebra of $Q^{d+1}$, take the sum of exterior multiplication by $(u_1,\dots,u_d,w^2)$ and contraction by $(a_1,\dots,a_d,w^2e)$. Its square is multiplication by $f$. The even-to-odd block is an injection over $Q$ between free modules of rank $2^d$. Its cokernel $N_b$ is annihilated by $f$ and is MCM over $A$, by the depth lemma. The two blocks give a minimal periodic free resolution over $A$; exactness follows by lifting a kernel vector to $Q$, applying the opposite block and cancelling $f$.

\emph{Finiteness.} The module $\mathcal P(N_b)$ has $n2^d$ generators and is MCM: applying $\mathcal P$ over $A$ gives a periodic resolution by finite free modules, so the module is a syzygy of arbitrarily high order. Each of its decompositions has at most $n2^d$ nonzero summands, by Nakayama's lemma. Graded finiteness therefore leaves only finitely many such modules up to isomorphism.

\emph{An invariant.} To reach a contradiction we use the rank of the linear part of a minimal presentation, evaluated at points of $\PP^d(k)$. This rank is an invariant even of the underlying module, since changes of bases act on the linear part by invertible constant matrices. Before applying $\mathcal P$, the linear block is exterior multiplication by $(u_1,\dots,u_d,0)$, using linear parts. After applying $\mathcal P$, each variable $X_i$ is replaced by $X_iT^{d_i}$, where $T$ cyclically shifts the basis indices. Identify the space of the $n$ copies with $H=k[t]/(t^n-1)$, so that $T$ is multiplication by $t$. At a point $\xi\in\PP^d(k)$, the substitution $X_i\mapsto\xi_it^{d_i}$ turns the first $d$ linear forms into a vector $\mathbf U=(U_1,\dots,U_d)$ over $H$.

Splitting off the last basis vector of $H^{d+1}$ identifies the evaluated block with the two parity blocks of exterior multiplication by $\mathbf U$ on $\bigwedge_HH^d$. Its $k$-rank is $n2^{d-1}$ exactly when this square-zero operator has image equal to its kernel, and this is equivalent to $(U_1,\dots,U_d)=H$. In one direction, contraction by a functional taking $\mathbf U$ to $1$ gives a contracting homotopy; in the other direction, the last cohomology is $H/(U_1,\dots,U_d)$. Consequently the rank drops exactly when
\[
\bigl[\,\zeta^{d_1}\xi_1:\dots:\zeta^{d_{d+1}}\xi_{d+1}\,\bigr]=b\qquad\text{for some }\zeta^n=1 .
\]
This uses only the maximal ideals of $H$, even when $H$ is not reduced. Each such locus is finite and contains $b$. Infinitely many points $b$ therefore give infinitely many different loci, and hence infinitely many non-isomorphic modules, a contradiction. Thus $f$ has order two. Since $\gr_\q A$ is the quotient by the initial form of $f$, we get $e(A)=2$.
\end{proof}

\subsection{The canonical cover of a surface}

We return to the normal surface $R$ of Section~\ref{sec:surface-test}. If the canonical class has order $n$, we grade its cover by $\ZZ/n$; the case $n=1$ means $A=R$.

\begin{proposition}\label{prop:cover}
Let $R$ be as in Theorem~\ref{thm:surface}. If $R$ has finite CM type, its divisor class group is finite. Whenever $[L]$ has finite order $n$, choose a trivialization $L^{[n]}\simeq R$ and form the cyclic cover
\[
A=\bigoplus_{i=0}^{n-1}L^{[i]},\qquad L^{[0]}=R .
\]
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Suppose that $R$ has finite CM type. Then $A$ is regular or a hypersurface of multiplicity two. If in addition $R$ contains a field and $A$ is singular, there is a presentation $A=k[[x,y,z]]/(f)$ with homogeneous variables and relation for the $\ZZ/n$-grading and with $\ord(f)=2$.
\item If $A$ has finite CM type, so does $R$. The converse holds when $n$ is invertible in $R$.
\end{enumerate}
In particular, in the equicharacteristic case with $n$ invertible, $R$ has finite CM type if and only if $A$ is regular or a rational double point. If the residue characteristic divides $n$, we use \textup{(1)} only as a necessary condition. Theorem~\ref{thm:surface} applies in either case.
\end{proposition}

\begin{proof}
\emph{The class group.} Every reflexive ideal of rank one is indecomposable and CM, so finite CM type implies that the whole divisor class group is finite. For the statements about the cover we assume only that $[L]$ has order $n$.

\emph{The cover is local and Gorenstein.} Products in $A$ are the ordinary products of fractional ideals, followed by inclusion into their reflexive hulls and, when the degrees wrap around, by the chosen identification. Associativity can be checked in the fraction field. The summands of nonzero degree, together with $\m$, form the unique maximal ideal $\q$ of $A$. Indeed, if $a\in A_i$ and $b\in A_{-i}$ with $i\neq 0$ satisfied $ab\in R^\times$, then $a$ would be a unit of $A$ and $A_i=Ra$, contrary to the order of $[L]$. Thus $A_iA_{-i}\subseteq\m$, and the $n$-th power of every homogeneous element of nonzero degree lies in $\m$. Modulo $\m A$ these elements generate a nilpotent ideal with quotient $k$, and every maximal ideal lies over $\m$ by finiteness. Thus $A$ is complete local, finite over $R$, and Cohen--Macaulay of dimension two. Pairing complementary degrees whose sum is $1$ modulo $n$ by multiplication identifies $A$ with $\Hom_R(A,L)$ as an $A$-module. The pairing is perfect away from the closed point, and hence perfect by reflexivity. (For $n=1$, use $L\simeq R$.) By the formula for the canonical module of a finite extension, $A$ is Gorenstein.

\emph{Graded modules over $A$.} Taking the degree-zero part gives an equivalence between graded CM $A$-modules, with degree-preserving maps, and $\CM R$. Its inverse is
\[
X\longmapsto\bigoplus_{i\in G}(A_i\otimes_RX)^{**},
\]
with duals over $R$. Indeed, away from $\m$ each $A_i$ is generated by a local homogeneous unit, so multiplication identifies the $i$-th part of a graded module with $A_i$ tensored with its degree-zero part there. All nonzero components of a graded CM module have depth at least two over $R$, so taking reflexive hulls recovers them everywhere. The action extends by Lemma~\ref{lem:depth}(1), since a Hom module of depth at least two is recovered from the punctured spectrum. The required identities hold there, hence everywhere. A system of parameters of $R$ shows that the resulting module is CM over $A$. The equivalence also gives a graded Krull--Schmidt theorem.

\emph{Proof of (1).} We follow Herzog's argument \cite[Theorem~8.14]{LW}. By the equivalence there are only finitely many graded indecomposable CM $A$-modules. Take graded free covers by lifting homogeneous bases modulo $\q$; they stay minimal after forgetting the grading. Graded syzygy permutes the nonfree indecomposables in this finite set. Indeed, given such an $X$, dualize a graded free cover of $\Hom_A(X,A)$ to obtain $0\to X\to F\to Y\to 0$, with $F$ graded free and $Y$ CM by Gorenstein duality; all duals here carry their natural grading by degrees of homogeneous maps. Schanuel's lemma gives $\Omega_AY\simeq X$ up to graded free summands. Every map $\Omega_AY\to A$ extends to the preceding free module, since $\Ext^1_A(Y,A)=0$, and so has image in $\q$ by minimality. Thus $\Omega_AY$ has no free summand, and cancellation gives $\Omega_AY\simeq X$. Some nonfree indecomposable summand $Z$ of $Y$ therefore satisfies $\Omega_AZ\simeq X$. Distinct $X$ require distinct $Z$, which proves the permutation assertion, by finiteness.

Decompose $\Omega^2_Ak$ into graded indecomposables and iterate. The number of summands cannot increase, and their numbers of generators are bounded. So the Betti numbers of $k$ over $A$ are bounded. The criterion of Gulliksen and Tate, as in \cite[proof of Theorem~8.14]{LW}, makes $A$ regular or a hypersurface. In the singular case, Lemma~\ref{lem:multiplicity} gives multiplicity two. If $R$ contains a field, take a coefficient field in $R=A_0$ and choose homogeneous minimal generators of $\q$. Lifting them to variables of the same degrees gives a graded surjection $k[[x,y,z]]\to A$. Its kernel is principal and homogeneous, so by Nakayama's lemma it has a homogeneous generator, of order two. This proves (1).

\emph{Proof of (2).} If $N$ is MCM over $A$, then so is $\mathcal P(N)$, since its underlying $R$-module is $N^{\oplus n}$. The diagonal $N\to\mathcal P(N)$ and the summation $\mathcal P(N)\to N$ are $A$-linear, and their composite is $n\cdot 1_N$. When $n$ is invertible, graded finiteness therefore implies ordinary finiteness, by the Krull--Schmidt theorem. Conversely, every $X\in\CM R$ is an $R$-direct summand of its graded lift constructed above. Thus ordinary finiteness over $A$ implies finiteness over $R$, for every $n$. The last assertion follows from the classification of surfaces \cite[Remark~1.3(1) and Theorem~1.4]{GK}.
\end{proof}

% ==================================================================
\section{A finite test for hypersurfaces}\label{sec:hypersurface-test}
% ==================================================================

In this section we give a finite test for isolated hypersurface singularities of dimension at least three. As in Section~\ref{sec:surface-test} we explore the Auslander--Reiten quiver starting from $R$; the difference is that the weight is now the number of generators, and the bound depends only on the dimension. We measure distances in the ordinary quiver of Section~\ref{sec:AR}, keeping $R$ as a vertex and forgetting the directions of arrows.

\begin{theorem}\label{thm:hypersurface}
Let $(R,\m,k)$ be a complete local hypersurface of dimension $d\ge 3$ with an isolated singularity and algebraically closed residue field. Put $\bb=3\cdot 2^d$. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $R$ has finite CM type.
\item Every indecomposable $X\in\CM R$ satisfies $\mu_R(X)\le\bb$.
\item Every vertex $X$ at distance at most $\bb$ from $R$ satisfies $\mu_R(X)\le\bb$.
\end{enumerate}
If $e(R)=2$, one may replace $\mu_R(X)$ by $\rank X$ and $\bb$ by $\bc=3\cdot 2^{d-1}$ throughout \textup{(2)} and \textup{(3)}.
\end{theorem}

We first give the elementary estimate on graphs used in the proof. Edges are counted with multiplicity.

\begin{lemma}\label{lem:graph}
Let $\mathcal G$ be a finite connected graph without loops, with positive vertex weights $h(v)$. Suppose that the numbers
\[
\delta(v)=2h(v)-\sum_{w\sim v}h(w)
\]
are nonnegative, and that at least one of them is positive. Then
\[
\max_vh(v)\le 3\max_{\delta(v)>0}h(v).
\]
\end{lemma}

\begin{proof}
\emph{The shape of $\mathcal G$.} No nonempty subgraph $\mathcal F$ can carry positive weights $u$ with $2u(v)=\sum_{w\sim_{\mathcal F}v}u(w)$ throughout $\mathcal F$. Indeed, multiply the inequalities $2h(v)\ge\sum_{w\sim_{\mathcal F}v}h(w)$ by $u(v)$ and sum over $\mathcal F$. The two sums agree, so every vertex of $\mathcal F$ has zero defect and no incident edge outside $\mathcal F$, and connectedness gives a contradiction. Taking $u=1$ excludes cycles, including double edges. Giving the centre weight two and the leaves weight one excludes a star with four leaves. Assigning weight two along a path and weight one to the two extra neighbours at each end excludes two trivalent vertices joined by a path. Thus $\mathcal G$ is a path, or a tree with exactly one trivalent vertex.

\emph{Reduction to a trivalent vertex.} At a vertex of maximum weight and zero defect, either the degree is three, or the degree is two and both neighbours also attain the maximum. Following the latter vertices, we reach either a positive defect or a trivalent vertex. We may therefore assume that the trivalent vertex has weight $H=\max h$ and defect zero.

\emph{The arms.} Let $\ell_1\le\ell_2\le\ell_3$ be the lengths of its three arms, and append a zero just beyond each leaf. The weights on each arm are concave, so at distance $j$ on an arm of length $\ell$ the weight is at least $(1-j/(\ell+1))H$. For $j=1$ this inequality is strict if the arm contains a positive defect, since then the successive differences decrease strictly at least once. Adding the three first weights and using zero defect at the trivalent vertex gives
\[
\sum_{i=1}^3\frac{1}{\ell_i+1}>1 .
\]
Hence the lengths are $(1,1,t)$, or $(1,2,t)$ with $t\le 4$. A positive defect on either of the first two arms has weight at least $H/3$. Otherwise these arms are linear: in the first case they both start at $H/2$, and in the second at $H/2$ and $2H/3$. The third arm then starts at $H$ or at $5H/6$, respectively. Up to and including its first positive defect, the weights are constant in the first case and decrease by $H/6$ per step in the second. In either case that defect has weight at least $H/3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hypersurface}]
The regular case is immediate. Otherwise $R$ is a normal domain, by Serre's criterion. For each nonfree indecomposable $X$ put
\[
h(X)=\mu_R(X)=\rank X+\rank\Omega X,\qquad b_X=a(R,X).
\]
Here $b_X$ is the free rank of $E(X)$.

\emph{Symmetries.} By reduced matrix factorizations \cite[Section~7.1 and Theorem~7.7]{LW}, $\Omega$ permutes the nonfree indecomposables, $\Omega^2X\simeq X$, and $h(\Omega X)=h(X)$. On the stable category the translate is $\tau=\Omega^{2-d}$. Indeed, $\Omega^2\Tr X$ is stably $X^*$, and duality interchanges syzygies and cosyzygies in the formula for $\tau$ \cite[Theorem~10.17]{LW}. Stable isomorphisms between nonfree indecomposables give actual isomorphisms, by the Krull--Schmidt theorem after cancelling free summands. Thus $\tau$ also preserves $h$.

\emph{The defect equation.} For nonfree $X$ and $Y$ we have $a(\Omega Y,\Omega X)=a(Y,X)$. Indeed, maps through free modules between such indecomposables lie in the square of the radical, so passing to the stable category preserves the spaces of irreducible maps; and $\Omega$ is an autoequivalence there, since $R$ is Gorenstein. Adding the rank equalities for the AR sequences ending in $X$ and in $\Omega X$ gives
\begin{equation}\label{eq:defect}
2h(X)-\sum_{Y\neq R}a(Y,X)\,h(Y)=b_X+b_{\Omega X}.
\end{equation}
The two left-hand terms of the sequences contribute $\rank\tau X+\rank\tau\Omega X=h(X)$, since $\tau$ permutes the pair $X,\Omega X$, with multiplicities.

\emph{Weights at positive defects.} We bound the weights where the right side of~\eqref{eq:defect} is positive. In the minimal CM approximation $0\to K\to E(R)\to\m\to 0$, the kernel has finite projective dimension, since $R$ is Gorenstein. It has depth at least two, by the depth lemma, so its projective dimension is at most $d-2$ if it is nonzero. Write $\beta_i$ for Betti numbers over $R$. For every nonfree indecomposable summand $Z$ of $E(R)$, periodicity and the long exact Tor sequence give
\[
h(Z)=\beta_{d-1}(Z)\le\beta_{d-1}(E(R))\le\beta_{d-1}(\m)=\beta_d(k)\le 2^d .
\]
For the last inequality, write $R=S/(f)$ with $S$ regular of dimension $d+1$. The change-of-rings spectral sequence $\Tor^R_p(k,\Tor^S_q(R,k))\Rightarrow\Tor^S_{p+q}(k,k)$ has only the rows $q=0,1$, both equal to $\Tor^R_*(k,k)$. The kernel of $d_2$ from $(i,0)$ to $(i-2,1)$ is $E^\infty_{i,0}$, of dimension at most $\binom{d+1}{i}$. Thus $\beta_i(k)\le\binom{d+1}{i}+\beta_{i-2}(k)$, with $\beta_j(k)=0$ for $j<0$. Summing the binomial coefficients of the parity of $d$ gives $2^d$. If $b_X>0$, the arrow $R\to X$ gives an arrow $\tau X\to R$, so $\tau X$ occurs in $E(R)$ \cite[Corollary~10.26 and Proposition~10.27]{LW}. Applying this also to $\Omega X$ proves $h(X)\le 2^d$ at every positive defect.

\emph{(1)$\Rightarrow$(2)$\Rightarrow$(3).} Delete $R$ and form the separated graph of Section~\ref{subsec:separated}, with weight $h$ on both copies of $X$. The permutation $\tau$ satisfies the mesh equation~\eqref{eq:mesh} and preserves $h$. Thus the automorphism $\Theta$ preserves weights, and~\eqref{eq:defect} computes the defect at both copies of $X$. Walks lift with the same weights, up to translation of their vertices. If $R$ has finite CM type, the quiver is connected by Lemma~\ref{lem:bounded}. From each nonfree vertex follow a shortest path to $R$, stopping at its last nonfree vertex $Z$. Either $R\to Z$ or $Z\to R$, so $b_Z>0$ or $b_{\tau^{-1}Z}>0$. Since $\tau$ is the identity or $\Omega$ on isomorphism classes, both copies of $Z$ have positive defect. The walk just constructed ends at a translate of such a copy, which again has positive defect. Every separated component therefore satisfies the hypotheses of Lemma~\ref{lem:graph}, and its weights are at most $3\cdot 2^d=\bb$. This proves (1)$\Rightarrow$(2), and (2)$\Rightarrow$(3) is immediate.

\emph{The rank version.} Suppose $e(R)=2$. A minimal reduction $\mathfrak a$ of $\m$ exists, since $k$ is infinite. For every MCM module $M$ the multiplicity formula gives
\[
\mu_R(M)\le\ell_R(M/\mathfrak aM)=e_{\mathfrak a}(M)=e(R)\rank M=2\rank M
\]
\cite[Chapter~4]{BH}. Apply this to $X$ and $\Omega X$. Both have $\rank X+\rank\Omega X$ generators, so their ranks agree and $h(X)=2\rank X$ for every nonfree indecomposable $X$. Dividing the weights and defects on the separated graph by two gives the global rank bound under~(1), and $\rank R=1\le\bc$.

\emph{(3)$\Rightarrow$(1).} We prove this for both choices of weight. Write $w$ for the weight and $\Gamma$ for its proposed bound, so that $(w,\Gamma)=(h,\bb)$ or, when $e(R)=2$, $(w,\Gamma)=(\rank,\bc)$. Suppose that $R$ has infinite CM type. By Lemma~\ref{lem:bounded}, the component of $R$ has unbounded ranks. Take a simple path from $R$ to a vertex of weight greater than $\Gamma$. Starting at a copy of its first nonfree vertex, follow the rest of the path in the separated graph. The initial vertex has positive defect and weight at most $\Gamma/3$, by the calculation above for neighbours of $R$. Erase closed subwalks, and stop at the first weight exceeding $\Gamma$. On the resulting simple path the weights are concave, by~\eqref{eq:defect}, so their successive differences are nonincreasing. The last difference is positive, so each difference is at least one. The first weight is at least two, since a vertex of weight one and positive defect cannot have a neighbour of weight greater than one. Thus the weights before the last are distinct integers in $[2,\Gamma]$, and there are at most $\Gamma-1$ edges. Projecting the path and restoring the initial edge from $R$ produces a vertex of weight greater than $\Gamma$ at distance at most $\Gamma$ from $R$, contradicting~(3).
\end{proof}

In practice one can first check the multiplicity, by Lemma~\ref{lem:multiplicity}, and then explore the ordinary quiver of an isolated double point in order of increasing distance from $R$, stopping at the first rank greater than $\bc$ or after the ball of radius $\bc$ has been checked. By local finiteness this is a finite test, in terms of AR sequences and decompositions into direct sums.

% ==================================================================
\section{The list in all dimensions}\label{sec:all-dims}
% ==================================================================

We now collect the pieces and prove Theorem~\ref{thm:all-dims}.

\begin{proof}[Proof of Theorem~\ref{thm:all-dims}]
Regular rings have finite CM type, by the Auslander--Buchsbaum formula.

\emph{Dimension zero.} The ring is Artinian, and all finite modules are CM. By \cite[Theorem~2.2]{LW}, finite CM type is equivalent to being a principal ideal ring. If $\m=(x)$, every nonzero ideal equals $(x^i)$ for the largest $i$ with the ideal contained in $(x^i)$, as one sees by taking an element of order $i$.

\emph{Dimension one.} Finite CM type implies regularity at every minimal prime, by \cite[Theorem~6.12]{LW}. A Cohen--Macaulay ring has no embedded primes, so the ring is reduced. Conversely, a complete reduced ring is analytically unramified, and finiteness of the normalization follows from \cite[Theorem~3.6(i)]{LW}. The two conditions in the statement are exactly the Drozd--Ro\u{\i}ter criterion \cite[Theorem~3.10]{LW}. Both results allow arbitrary characteristic.

\emph{Dimension two.} Normality is necessary, by the isolated singularity theorem and Serre's criterion. Theorem~\ref{thm:surface} and Corollary~\ref{cor:rank-seven} then apply. For example, when $\charac k=0$, the familiar equivalent description is $k[[x,y]]^G$ with $G$ a finite subgroup of $\GL_2(k)$ \cite[Theorems~0.1 and 0.2]{To}. The surface test needs no assumption about quotient presentations.

\emph{Dimension at least three.} Theorem~\ref{thm:main} treats the rings that are not Gorenstein. For a singular Gorenstein ring, finite CM type bounds the numbers of generators of the indecomposable CM modules. Since $R$ is complete, Herzog's theorem \cite{He}, \cite[Theorem~8.14]{LW} makes it a hypersurface. It has an isolated singularity by \cite[Theorem~6.12]{LW}, and multiplicity two by Lemma~\ref{lem:multiplicity}. Now apply Theorem~\ref{thm:hypersurface} for the criterion in both directions. In the equicharacteristic case, the hypersurface assertion is equivalent to the list below, by \cite[Definition~1.2 and Theorem~1.4]{GK}; see also \cite{Kn}, \cite{BGS} and \cite[Theorems~8.7 and 8.25--8.27]{LW}.
\end{proof}

\subsection{Equicharacteristic hypersurfaces}\label{subsec:tables}

For convenience we give the tables in every positive dimension $d$. Each equation is taken up to formal change of coordinates and multiplication by a unit. In each row, choose \emph{one} of the listed correction terms and add it to the base equation; a zero means the unmodified equation. All added variables are new. The ring is the quotient of the power series ring in the resulting $d+1$ variables by this single equation.

\medskip\noindent\textbf{Characteristic different from two.} Add $z_1^2+\dots+z_{d-1}^2$ to a curve equation from the following table. In characteristic zero and in characteristics greater than five, all corrections are zero.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l|c|c|c@{}}
 & base equation & $\charac k=3$ & $\charac k=5$\\
\hline
$A_n$ $(n\ge 1)$ & $x^2+y^{n+1}$ & $0$ & $0$\\
$D_n$ $(n\ge 4)$ & $x^2y+y^{n-1}$ & $0$ & $0$\\
$E_6$ & $x^3+y^4$ & $0,\ x^2y^2$ & $0$\\
$E_7$ & $x^3+xy^3$ & $0,\ x^2y^2$ & $0$\\
$E_8$ & $x^3+y^5$ & $0,\ x^2y^3,\ x^2y^2$ & $0,\ xy^4$
\end{tabular}
\end{center}

\medskip\noindent\textbf{Characteristic two, odd dimension.} For $d=2a+1$, add $\sum_{i=1}^au_iv_i$ to one of the following curve equations. In the two rows with an index $r$, its range is $1\le r\le m-1$, interpreted as empty for $m=1$.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l|c|c@{}}
 & base equation & correction\\
\hline
$A_{2m-1}$ $(m\ge 1)$ & $x^2+xy^m$ & $0$\\
$A_{2m}$ $(m\ge 1)$ & $x^2+y^{2m+1}$ & $0,\ xy^{2m-r}$\\
$D_{2m}$ $(m\ge 2)$ & $x^2y+xy^m$ & $0$\\
$D_{2m+1}$ $(m\ge 2)$ & $x^2y+y^{2m}$ & $0,\ xy^{2m-r}$\\
$E_6$ & $x^3+y^4$ & $0,\ xy^3$\\
$E_7$ & $x^3+xy^3$ & $0$\\
$E_8$ & $x^3+y^5$ & $0$
\end{tabular}
\end{center}

\medskip\noindent\textbf{Characteristic two, even dimension.} For $d=2a+2$, add $\sum_{i=1}^au_iv_i$ to one of the following surface equations. In the two $D$ rows the range is $1\le r\le m-1$.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l|c|c@{}}
 & base equation & correction\\
\hline
$A_n$ $(n\ge 1)$ & $z^{n+1}+xy$ & $0$\\
$D_{2m}$ $(m\ge 2)$ & $z^2+x^2y+xy^m$ & $0,\ xy^{m-r}z$\\
$D_{2m+1}$ $(m\ge 2)$ & $z^2+x^2y+y^mz$ & $0,\ xy^{m-r}z$\\
$E_6$ & $z^2+x^3+y^2z$ & $0,\ xyz$\\
$E_7$ & $z^2+x^3+xy^3$ & $0,\ x^2yz,\ y^3z,\ xyz$\\
$E_8$ & $z^2+x^3+y^5$ & $0,\ xy^3z,\ xy^2z,\ y^3z,\ xyz$
\end{tabular}
\end{center}

For example, in characteristic two the suspension of the node $xy$ in dimension three is $xy+uv$. Replacing $uv$ by $u^2+v^2$ would replace a hyperbolic plane by a square, since $u^2+v^2=(u+v)^2$ in characteristic two.

% ==================================================================
\section{Perfect residue fields and consequences}\label{sec:perfect}
% ==================================================================

We now allow $k$ to be any perfect field; this includes every field of characteristic zero and all finite fields. We first explain what happens when the residue field is extended to an algebraic closure, and then recover the two families over $k$. At the end we draw some numerical and geometric consequences.

\subsection{Extending the residue field}

Let $K$ be an algebraic closure of $k$. For a perfect field $\ell$ put $C(\ell)=\ell$ in characteristic zero and $C(\ell)=W(\ell)$ in characteristic $p>0$. Choose a coefficient map $C(k)\to R$ by Cohen's structure theorem \cite[Tag~032A]{SP}, using reduction modulo $p$ in equal characteristic $p$. For a presentation
\[
P=C(k)[[X_1,\dots,X_e]]\twoheadrightarrow R=P/\mathfrak a
\]
sending the variables to generators of $\m$, put $P_K=C(K)[[X_1,\dots,X_e]]$ and $R_K=P_K/\mathfrak aP_K$. The regular parameters of $P$ remain regular parameters in $P_K$, so $P\to P_K$ is flat, by the Koszul resolution and the local criterion for flatness \cite[Tag~00MK]{SP}. Thus $R\to R_K$ is faithfully flat and local, with closed fibre $K$. Dimension, embedding dimension, multiplicity and the MCM property are preserved. For each $a\ge 1$ there is an identification
\begin{equation}\label{eq:truncation}
R_K/\m^aR_K=C(K)\otimes_{C(k)}(R/\m^a).
\end{equation}
Indeed, after truncation the variables are nilpotent, so one may use polynomials. This describes $R_K$ as the $\m$-adic completion of the extension of scalars.

\begin{lemma}\label{lem:descent}
The ring $R$ has finite CM type if and only if $R_K$ does.
\end{lemma}

\begin{proof}
\emph{Descent.} Descent follows from \cite[Theorem~11.1]{LW}. We also record how to descend an additive generator. Let $B=R_K$. If $B\otimes_RX\in\add_B(B\otimes_RT)$, then $X\in\add_RT$. Indeed, this condition says that $1_X$ lies in the image of
\[
\Hom_R(T,X)\otimes_R\Hom_R(X,T)\longrightarrow\End_R(X),\qquad f\otimes g\longmapsto fg ,
\]
and that descends by faithful flatness and finite presentation.

\emph{Ascent: modules of finite length.} Let $\CM R=\add T$. We first show that
\[
\Omega^d_BQ\in\add_B(B\otimes_RT)\qquad\text{for every $B$-module $Q$ of finite length.}
\]
Choose $a$ with $\m^aQ=0$. A finite presentation of $Q$ over the ring in~\eqref{eq:truncation} is defined over some finite extension $\ell/k$ inside $K$. In characteristic zero this uses just finitely many coefficients. In residue characteristic $p$, the ideal $\m^a$ contains $p^a$, and each coefficient in $W(K)/p^aW(K)$ involves only $a$ Witt coordinates, which lie in some finite extension of $k$ \cite[Appendix~A.2]{FO}. Thus $Q=B\otimes_{R_\ell}Q_\ell$ for a module $Q_\ell$ of finite length over $R_\ell=C(\ell)\otimes_{C(k)}R$. The extension $R_\ell/R$ is finite \'etale and local. Indeed, $\ell/k$ is separable. In positive characteristic, lifts of a $k$-basis of $\ell$ form a $W(k)$-basis of $W(\ell)$, by successive approximation and $p$-adic separatedness; the relative differentials vanish modulo $p$, and hence vanish by Nakayama's lemma. The closed fibre of $R_\ell/R$ is $\ell$. Since $C(\ell)$ is finite free over $C(k)$, the ring $R_\ell$ has the same power series presentation with coefficients extended to $C(\ell)$, so $R_\ell\to B$ is flat by the same argument as for $R\to B$. By separability, multiplication $R_\ell\otimes_RR_\ell\to R_\ell$ splits as a map of $R_\ell$-bimodules. Thus $Q_\ell$ is a direct summand of $R_\ell\otimes_RQ_\ell$. Minimal free resolutions remain minimal under flat local base change. Hence $\Omega^d_BQ$ is a direct summand of $B\otimes_R\Omega^d_RQ_\ell$, and the claim follows by the depth lemma.

\emph{Ascent: MCM modules.} Let $X$ be an MCM $B$-module that is locally free on the punctured spectrum of $B$. The modules $\Ext^i_B(X,\Omega^j_BX)$ have finite length for $1\le i,j\le d$. Choose powers of a system of parameters annihilating all these groups. The resulting sequence $\mathbf a$ is regular on $B$, and on $X$ if $X\neq 0$. By \cite[Proposition~2.2]{T},
\[
\Omega^d_B(X/\mathbf aX)\simeq\bigoplus_{j=0}^d\bigl(\Omega^j_BX\bigr)^{\oplus\binom dj}.
\]
It follows that $X\in\add_B(B\otimes_RT)$, and by the Krull--Schmidt theorem there are only finitely many such indecomposable $X$. Now \cite[Corollary~1.2]{DT} shows that $B$ is regular on its punctured spectrum. Every MCM module is therefore locally free there, which proves ascent.
\end{proof}

\begin{remark}\label{rem:strict-henselization}
There is also an intrinsic description of $R_K$. Since $R$ is henselian and $k$ is perfect, the filtered colimit of the finite \'etale local rings $R_\ell$ above is the strict henselization of $R$ for the chosen $K$ \cite[Tag~0BSL]{SP}. By~\eqref{eq:truncation}, the reduction of this colimit modulo $\m^a$ is $R_K/\m^aR_K$ for each $a$. Thus $R_K$ is its completion. In characteristic zero the colimit itself is $K\otimes_kR$.
\end{remark}

\subsection{The two families over a perfect field}

\begin{theorem}\label{thm:perfect}
Theorem~\ref{thm:main} and the lists in Proposition~\ref{prop:lists} hold over any perfect residue field, with the same definitions of \textup{(S)} and \textup{(V)}.
\end{theorem}

\begin{proof}
\emph{Invariants.} Canonical modules commute with the extension $R\to R_K$, by the description $\omega_R=\Ext^{\dim P-d}_P(R,P)$ \cite[Chapter~3]{BH}. The same holds for ordinary duals, by flatness and finite presentation, and hence for reflexive powers. In particular, the type and the trace of the canonical module are preserved.

\emph{Necessity.} Suppose that $d\ge 3$ and that $R$ is non-Gorenstein of finite CM type. Then $R$ is a normal domain, by the isolated singularity theorem and Serre's criterion. By Lemma~\ref{lem:descent} and Theorem~\ref{thm:main}, $d=3$ and $R_K$ belongs to one of the two families. Write $L=\omega_R$ and $I=L^*$.

If $R_K$ is a scroll, then $\mu_R(L)=2$, $\mu_R(I)=3$, and multiplication induces a surjection
\[
\ol L\otimes_k\ol I\longrightarrow\m/\m^2
\]
whose kernel is generated by a tensor of rank two. Indeed, over $K$ the generators $(1,t)$ and $(x,y,u)$ of Section~\ref{sec:two-threefolds} give the matrix with rows $(x,y,u)$ and $(y,z,v)$, and ranks of matrices descend. Over $R$, the matrix of products of minimal generators has vanishing minors and satisfies the same condition on linear relations. The last step of the proof of Proposition~\ref{prop:scroll}, using a minimal Cohen presentation, now shows that $R$ belongs to (S) over $k$.

In the other case $\mu_R(I)=3$, $LI=\m$ and $L^{[2]}\simeq R$. Indeed, the corresponding statements over $R_K$ follow from the necessity proof of Theorem~\ref{thm:main}. The equality of ideals descends by faithful flatness, and a minimal generator of $L^{[2]}$ gives an isomorphism with $R$, since it does so after extension. The double cover at the end of Section~\ref{sec:surface} works over $k$ and shows that $R$ belongs to (V).

\emph{Sufficiency.} Choose the coefficient map from the given presentation. For (S), use the five specified parameters of $Q$. If $Q$ has mixed characteristic, it has a presentation
\[
Q=W(k)[[X_1,\dots,X_5]]/(p-G),\qquad G\in(X_1,\dots,X_5):
\] one can express $p$ in the parameters with zero constant term, and the quotient is regular of dimension five and surjects onto $Q$, so it equals $Q$. It remains regular with the same parameters after replacing $W(k)$ by $W(K)$. If $Q$ has equal characteristic, it is simply a power series ring. The minors therefore define a member of (S) over $K$. For (V), the regular cover has the same presentation over the extended coefficient ring. Since $S$ is finite over $R$ with $\sqrt{\m S}=\q$, completion preserves the decomposition $S=R\oplus S_1$, and the even part of the extended cover is $R_K$. In both cases Lemma~\ref{lem:descent} proves finiteness.

\emph{The lists.} Every module in the displayed lists is defined by duality and minimal syzygies, which commute with this extension. The listed modules are pairwise non-isomorphic and indecomposable, since they are so after extension. Their sum is an additive generator, by the descent statement in the proof of Lemma~\ref{lem:descent}.
\end{proof}

\begin{remark}\label{rem:perfect-tests}
For a perfect field one can also apply the surface and hypersurface tests to $R_K$, by Lemma~\ref{lem:descent}. The numerical rank criterion of Corollary~\ref{cor:rank-seven} is stated over the algebraically closed field. In characteristic zero, the two-dimensional classification over $k$ can equivalently be expressed by semilinear invariant rings $\ell[[x,y]]^G$, where $\ell/k$ is a finite Galois extension, $G\subseteq\GL_2(\ell)\rtimes\Gal(\ell/k)$ is a finite subgroup, and $\ell^G=k$ \cite[Theorems~0.3 and 0.4]{To}.
\end{remark}

\subsection{Numerical and geometric consequences}

The following consequences concern the question of Eisenbud and Herzog \cite[p.~352]{EH} and the conjectures in \cite[Conjectures~6.20 and 6.21]{LW}.

\begin{corollary}\label{cor:consequences}
Assume that $k$ is perfect, $d\ge 3$ and $R$ has finite CM type.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In the non-Gorenstein cases $\tr_R(\omega_R)=\m$, and the numerical invariants, with $L=\omega_R$ and $I=L^*$, are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccccc@{}}
\toprule
 & $d$ & $\edim R$ & $e(R)$ & $\mu_R(L)$ & $\mu_R(I)$\\
\midrule
(S) & 3 & 5 & 3 & 2 & 3\\
(V) & 3 & 6 & 4 & 3 & 3\\
\bottomrule
\end{tabular}
\end{center}
\item If $d\ge 4$, every reflexive $R$-module of rank one is free.
\item The ring has minimal multiplicity, that is, $e(R)=\edim R-d+1$. If $k$ is algebraically closed of characteristic zero, then $R$ has a rational singularity.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) We may pass to $R_K$, by Lemma~\ref{lem:descent} and the proof of Theorem~\ref{thm:perfect}. The trace and the numbers of generators were computed in the proof of Theorem~\ref{thm:main}. For the scroll, the associated graded ring in Lemma~\ref{lem:scroll-domain} has Hilbert function
\[
\sum_{i=0}^n(n+i+1)=\frac{(n+1)(3n+2)}{2},
\]
by counting the possible exponents of $t$ in degree $n$. For the even subring, the six quadrics are independent modulo $\m^2$, since $\m^2S\subseteq\q^4$. Every monomial of degree four is divisible by one of the three squares. Thus $\m^2=(x^2,y^2,z^2)\m$, and $e(R)=\ell_R\bigl(R/(x^2,y^2,z^2)\bigr)=4$, by Section~\ref{sec:two-threefolds}.

(2) By Theorem~\ref{thm:perfect} the ring is Gorenstein, and hence a complete intersection by Herzog's theorem \cite{He}, \cite[Theorem~8.14]{LW}. Grothendieck's parafactoriality theorem \cite[Tag~0F2I]{SP}, see also \cite[Expos\'e~XI]{SGA2}, gives $\Pic(U)=0$ for the punctured spectrum $U$. A reflexive module of rank one restricts to a line bundle on $U$, because $U$ is regular, and it is recovered from its restriction by taking sections.

(3) For the multiplicity formula, pass to $R_K$; it follows from (1) and Theorem~\ref{thm:all-dims}, including the regular case. For rationality in characteristic zero, the Gorenstein case follows from \cite[Theorem~8.15 and Corollary~8.16]{LW}. The other two rings are the completions at the vertex of the affine cones over the following smooth polarized surfaces $(X,H)$; we use the quotient convention for projective bundles.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\toprule
 & $X$ & $H$\\
\midrule
(S) & $\PP_{\PP^1}\bigl(\mathcal O(2)\oplus\mathcal O(1)\bigr)$ & $\mathcal O_X(1)$\\
(V) & $\PP^2$ & $\mathcal O_{\PP^2}(2)$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, the sections of $H^n$ have as a basis the monomials counted in the scroll calculation and the monomials of degree $2n$ in three variables, respectively. The total space of $H^{-1}$ resolves the cone. It is the closed incidence variety of a point of $X$ and a vector on the line that the point represents, so the map to the cone is proper and is an isomorphism away from the vertex. Its projection to $X$ is affine, with direct image of the structure sheaf equal to $\bigoplus_{n\ge 0}H^n$. For $n\ge 0$ and $i>0$ we have $H^i(X,H^n)=0$. For the scroll this follows by projecting to $\PP^1$, since the direct image is $\bigoplus_{j=0}^n\mathcal O_{\PP^1}(n+j)$ with no higher direct images. For the plane it is the usual vanishing for $\mathcal O_{\PP^2}(2n)$.

Thus the resolution has no higher direct images of its structure sheaf, and its global functions give the ring of the cone. These statements persist under flat base change to the completed local ring at the vertex \cite[III, Proposition~9.3]{H}. The source stays regular, since the completion map of an excellent local ring is regular and regular morphisms are preserved under base change. This proves rationality.
\end{proof}

% ------------------------------------------------------------------
\subsection*{Use of AI tools}
The following AI systems were used in the preparation of this paper: ChatGPT~6.3 Astra Ultra (OpenAI), Gemini~4 Neon (Google) and Claude Opus~5.5 (Anthropic).

% ------------------------------------------------------------------

\end{document}